\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[left=22mm,right=22mm,top=21mm,bottom=21mm,
            headheight=15pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{etoolbox,fancyhdr}
\newcommand{\Needspace}[1]{\par\penalty-100\begingroup
    \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\relax\vfil\break\fi
    \endgroup}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksdepth=1]{hyperref}
\hypersetup{pdftitle={Levi-flat hypersurfaces and laminations on rational surfaces},
 pdfauthor={Kefeng Liu and Liangdi Zhang},pdfsubject={Laminations and fibrations on surfaces of Fano type and rational elliptic surfaces},
 pdfkeywords={Levi-flat hypersurface, lamination, holomorphic foliation, Fano type, rational surface, elliptic fibration}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3ex \@plus -1ex \@minus -.2ex}{1.5ex \@plus .2ex}%
  {\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.5ex \@plus -.8ex \@minus -.2ex}{1ex \@plus .2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand*\l@section[2]{\@dottedtocline{1}{0pt}{1.6em}{#1}{#2}}
\renewcommand\tableofcontents{%
  \par\smallskip\begingroup\small\setlength{\parskip}{0pt}
  \centerline{\textsc{Contents}}\nobreak\smallskip
  \@starttoc{toc}\endgroup\par}
\AtBeginEnvironment{proof}{\@beginparpenalty\@M}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newtheorem{defn}[thm]{Definition}
\pretocmd{\section}{\par\Needspace{6\baselineskip}}{}{}
\pretocmd{\subsection}{\par\Needspace{6.8\baselineskip}}{}{}
\newcommand{\keephead}[1]{\AtBeginEnvironment{#1}{\par\Needspace{3.5\baselineskip}}}
\forcsvlist{\keephead}{thm,prop,cor,lem,ex,rem,defn}
\numberwithin{equation}{section}
\newcommand{\CC}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\DD}{\mathbb D}
\newcommand{\F}{\mathcal F}
\newcommand{\OO}{\mathcal O}
\newcommand{\cN}{\mathcal N}
\newcommand{\cT}{\mathcal T}
\newcommand{\db}{\bar\partial}
\newcommand{\eps}{\varepsilon}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\NE}{\overline{\mathrm{NE}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sing}{Sing}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\rank}{rank}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{1pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Levi-flat hypersurfaces and laminations\\[3pt]
on rational surfaces\par}
\smallskip
{\large Kefeng Liu and Liangdi Zhang\par}
\end{center}

\begin{abstract}
On a smooth projective surface of Fano type, the connected closed
$C^{1,1}$ Levi-flat hypersurfaces are the inverse images of embedded
$C^{1,1}$ circles of regular values under rational curve fibrations.
In particular, $\PP^2$ contains no such hypersurface. We obtain a
corresponding classification in higher dimensions by taking very
ample surface sections of Fano type. In a smooth family of elliptic
curves, let a fiber of finite period order $m$ be a leaf of a $C^m$
Levi-flat hypersurface. If the transverse line varies along the leaf,
the modulus of continuity of the $m$th derivatives is at least
$c h\log(1/h)$ for all sufficiently small $h>0$. We construct germs
attaining this order. On nonisotrivial rational elliptic surfaces,
the period orders and fiber multiplicities give a sufficient
regularity bound for the global classification.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.}
Primary 32V15, 32S65. Secondary 14J26, 14J27, 37F75.\par
\par}
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $f$ be a fibration from a smooth projective variety onto a
smooth curve, with connected fibers. If $\Gamma$ is an embedded
$C^{1,1}$ circle of regular values, then $f^{-1}(\Gamma)$ is
Levi-flat. When does every connected closed $C^{1,1}$ Levi-flat
hypersurface arise this way?

To find a compact leaf in each leaf closure, it suffices to
study minimal sets. We begin with holomorphic foliations on
surfaces of Fano type.

\begin{thm}\label{t:klt}
Let $\F$ be a holomorphic foliation by curves on a projective
surface $Y$ of Fano type. Every compact minimal set in
$Y_{\reg}\setminus\sing\F$ is a compact leaf.
\end{thm}

We allow quotient singularities because they can arise when
we contract curves disjoint from the minimal set.

Let $S$ be a smooth projective surface of Fano type and
$\mathcal K\subset S$ a nonempty compact lamination by Riemann
surfaces locally contained in $C^{1,1}$ real hypersurfaces.

If a minimal set in $\mathcal K$ had no compact leaf, local
containment would allow its tangent lines to extend to a
holomorphic foliation on $S$, contradicting Theorem~\ref{t:klt}.
On $S$, accumulated compact leaves are rational, so Reeb stability
gives compactness of the nearby leaves as well.

\begin{thm}\label{t:lam}
Every leaf of $\mathcal K$ is compact. If no plaque is transversely
isolated, then
\begin{equation}\label{e:preimage}
                  \mathcal K=f^{-1}(B)
\end{equation}
for a rational curve fibration $f:S\to\PP^1$ and a compact set $B$
of regular values.
\end{thm}

For a Levi-flat hypersurface the transversals are intervals.
Local sections of $f$ in~\eqref{e:preimage} identify them with
arcs of $B$.

\begin{cor}\label{t:main}
On $S$, the connected closed $C^{1,1}$ Levi-flat hypersurfaces
are precisely the inverse images of $C^{1,1}$ embedded circles
of regular values under rational curve fibrations to $\PP^1$.
The fibration is unique up to an automorphism of $\PP^1$.
\end{cor}

\par\Needspace{6.5\baselineskip}
In $\PP^n$ for $n\ge3$, Lins Neto~\cite[Theorem~2]{LN} excluded
closed real analytic Levi-flat hypersurfaces, Siu~\cite[Main Theorem]{Siu}
treated the sufficiently smooth case, and Cao and Shaw~\cite{CS}
the Lipschitz case. Shafikov~\cite{Sh} surveys the problem.
Ohsawa~\cite[Theorem~0.1]{Oh} and Brinkschulte~\cite[Theorem~1.1]{Bri}
obtained obstructions from positivity of the normal bundle.

On a transverse surface section of Fano type,
Corollary~\ref{t:main} describes each component of the intersection
with a closed $C^{1,1}$ Levi-flat hypersurface as a union of fibers.
When does the hypersurface itself come from a fibration of the
ambient variety?

Let $V$ be a smooth projective variety of dimension $n\ge2$.
For $n=2$ assume that $V$ is of Fano type. For $n\ge3$ fix very
ample divisors $H_1,\ldots,H_{n-2}$ whose general complete
intersection is a surface of Fano type.

\begin{thm}\label{t:high}
Every connected closed $C^{1,1}$ Levi-flat hypersurface in $V$ is
the inverse image of a $C^{1,1}$ embedded circle of regular values
under a fibration $V\to\PP^1$.

If the Picard number of $V$ is one, no such hypersurface exists.
In this case every nonempty compact subset of $V$
laminated by complex hypersurfaces and locally contained in
$C^{1,1}$ real hypersurfaces is a single smooth algebraic divisor.
\end{thm}

Since $-K_{\PP^2}$ is ample and $\rho(\PP^2)=1$,
Theorem~\ref{t:high} gives, under the local $C^{1,1}$ containment
hypothesis, a negative answer to the question posed by
Forn\ae ss and Sibony~\cite{FS}, ``Does there exist a compact
laminated set $X$ in $\PP^2$ which is not a compact Riemann
surface?''

\begin{cor}\label{c:plane}
There is no closed $C^{1,1}$ Levi-flat hypersurface in $\PP^2$.
More generally, every nonempty compact set in $\PP^2$ laminated
by Riemann surfaces and locally contained in $C^{1,1}$ real
hypersurfaces is a single smooth algebraic curve.
\end{cor}

In $\PP^2$, Adachi and Brinkschulte~\cite[Main Theorem]{ABRic}
obtained a curvature bound for closed oriented $C^2$ Levi-flats,
Iordan and Lempert~\cite[Appendix, Theorem~4]{Io} excluded smooth
CR embeddings of certain circle suspensions, and Alkateeb and
Rebelo~\cite[Theorem~A]{AR} constructed singular Levi-flats.

While revising our first draft, we learned of the research manuscript
in the dataset curated by M.~Adachi~\cite{AdData}. It proposes
proofs of two results for $\PP^2$. Theorem~A asserts that every
regular leaf accumulates at a singularity
(Corollary~\ref{r:plane}), and Theorem~B excludes smooth closed
Levi-flat hypersurfaces. In Section~\ref{sec:energy} we
adapt the transverse metric and curvature integral of
\cite[\S\S2--6]{AdData} to surfaces with quotient singularities.
The argument in~\cite[\S7]{AdData} starts with smooth transverse
jets. In Section~\ref{sec:jets} we recover the higher coefficients
of the plaque slope from a first-order approximation on a perfect
transversal. The essential estimate controls the oscillation of
divided differences.

\smallskip
The compactness argument on $S$ uses the rationality of
accumulated compact leaves. When the anticanonical class is
semiample of square zero, elliptic leaves can occur.

Let $Z$ be a smooth projective surface with $H^1(Z,\OO_Z)=0$.
Assume that $-K_Z$ is semiample, $-K_Z\not\equiv0$ and $K_Z^2=0$.
A free multiple of $-K_Z$ defines a genus one fibration
$p:Z\to\PP^1$ after Stein factorization. Let $\mathcal L\subset Z$
be a nonempty compact lamination by Riemann surfaces locally
contained in $C^{1,1}$ real hypersurfaces.

\begin{thm}\label{t:ell}
Every leaf closure in $\mathcal L$ contains a compact leaf.
Each transversely accumulated compact leaf is a fiber of a rational
curve fibration or the smooth support of a fiber of $p$.
\end{thm}

To study the elliptic case, consider a holomorphic family
$q:\mathcal E\to\DD$ of elliptic
curves. Suppose $E=q^{-1}(b)$ is a leaf of a $C^1$ hypersurface
$M$ foliated by complex curves. If $M$ is a union of fibers, the
line $dq(T_xM)\subset T_b\DD$ is constant along $E$. How smooth
can $M$ be if this line varies?

By Barrett and Forn\ae ss~\cite[p.~171]{BF}, a continuous foliation
by complex curves on a $C^m$ hypersurface is $C^m$, even for $m=1$.
To measure the variation of the fibers, choose a marked period
ratio $\tau$ and put
\begin{equation}\label{e:degree}
               m(E)=\ord_b(\tau-\tau(b)).
\end{equation}
Fractional linear changes of marking preserve $m(E)$.
We set $m(E)=\infty$ for constant $\tau$.

For $M$ of class $C^m$, choose finitely many graph charts on
compact convex domains whose interiors cover $E$. Write $\mu_M(h)$
for the maximum oscillation of the $m$th derivatives of the graph
functions over pairs at distance at most $h$ in a common chart.

\par\Needspace{7.5\baselineskip}
\begin{thm}\label{t:period}
Suppose $m=m(E)<\infty$ and $M$ is $C^m$. If the line $dq(T_xM)$
varies along $E$, there are constants $c_M>0$ and $h_0>0$ such that
\begin{equation}\label{e:little}
                \mu_M(h)\ge c_M h\log(1/h)\qquad(0<h<h_0).
\end{equation}
Conversely, every family with $m(E)=m$ admits an embedded $C^m$
Levi-flat germ along $E$ with varying line and $\mu_M(h)=O(h\log(1/h))$.
\end{thm}

The constants may depend on the charts. Even along a sequence
$h\downarrow0$, the bound $\mu_M(h)=o(h\log(1/h))$ forces the
line to be constant.

For the global classification on $Z$, assume that the
$j$-invariant of $p$ is nonconstant. Let $\Sigma_p$ consist of the
values with singular fiber support. For $b\notin\Sigma_p$ write
$p^*(b)=d_bE_b$ with $E_b$ smooth. In a coordinate $t$ centered
at $b$, normalizing the base change $t=w^{d_b}$ gives a smooth
family with marked period $\widehat\tau_b(w^{d_b})$. Put
\begin{equation}\label{e:maxperiod}
 m_b=\ord_{t=0}\big(\widehat\tau_b(t)-\widehat\tau_b(0)\big),\qquad
 m_p=\max_{b\notin\Sigma_p}d_bm_b,\qquad
 d_*=\max_{b\notin\Sigma_p}d_b .
\end{equation}
The period on the cover has order $d_bm_b$. By
Theorem~\ref{t:period}, a $C^{m_p,1}$ Levi-flat hypersurface
has constant transverse line along each compact vertical leaf
on the cover.

\begin{thm}\label{t:ellbound}
For every integer $r\ge m_p$, a connected closed $C^{r,1}$ Levi-flat
hypersurface in $Z$ is the inverse image of a $C^{r,1}$ embedded
circle of regular values under $p$ or a rational curve fibration.
Moreover, $m_p\le9d_*$. In the absence of multiple fibers, $r=9$
suffices, and $r=2$ suffices for general Weierstrass coefficients.
\end{thm}

\smallskip
Section~\ref{sec:motion} establishes a first-order transverse
estimate and constructs metrics of positive leafwise curvature.
Section~\ref{sec:jets} recovers a holomorphic foliation near a
minimal set and extends it over the surface. In
Section~\ref{sec:energy} we prove that a proper compact minimal set
without compact leaves forces $N^2\le0$ for the normal class $N$.
In the equality case on a smooth surface we construct local
holomorphic first integrals on the complement of the minimal set,
including at the singularities of the foliation
(Proposition~\ref{p:equality}).

Section~\ref{sec:pencils} proves Theorem~\ref{t:klt} by contracting
curves and deduces Theorem~\ref{t:lam} and Corollary~\ref{t:main}.
Section~\ref{sec:higher} proves Theorem~\ref{t:high} by slicing.
Section~\ref{sec:elliptic} proves Theorem~\ref{t:ell} and reduces
the classification to the transverse line along elliptic leaves.
Section~\ref{sec:period} proves the sharp local bound in
Theorem~\ref{t:period} and uses the ramification of $j$ to deduce
Theorem~\ref{t:ellbound}.

\section{Preliminaries}\label{sec:motion}

\subsection{Plaques and transverse derivatives}

In a flow box for a lamination $\mathcal K$ by complex
hypersurfaces in a complex $n$-fold $\mathcal X$, the plaques
are disjoint holomorphic graphs
\[
               w=\phi(z,t),\qquad \phi(0,t)=t,\qquad t\in T .
\]
Here $z$ ranges over a ball in $\CC^{n-1}$ and $T$ is relatively
closed in a transverse disc. The graphs vary continuously with
$t$. We work on smaller boxes for the estimates below.

For $C^1$ Levi-flat hypersurfaces we assume a foliation by
complex hypersurfaces is given. In class $C^{1,1}$ this is
equivalent to vanishing of the Levi form almost everywhere.
Indeed, this vanishing makes the Lipschitz complex tangent
distribution involutive almost everywhere. The Lipschitz
Frobenius theorem~\cite{Simic} (see also~\cite[Proposition~1.11]{Yao})
gives integral graphs, holomorphic by the Cauchy--Riemann
equations.

\begin{defn}\label{d:approx}
The plaques admit a first-order transverse approximation if
they satisfy, in a covering by flow boxes,
\begin{equation}\label{e:motion}
 \phi(z,t)-\phi(z,s)=u(z,s)(t-s)+O_\alpha(|t-s|^{1+\alpha})
                   \qquad(0<\alpha<1).
\end{equation}
Here $u(\cdot,s)$ is holomorphic, $0<c\le|u|\le C$, and the same
$u$ works for all $\alpha$. The error bound is uniform for nearby
$s,t\in T$ on smaller boxes, with constant depending on $\alpha$.
\end{defn}

The proofs of Theorems~\ref{t:lam} and~\ref{t:ell} and the
lamination assertion of Corollary~\ref{c:plane} require only
\eqref{e:motion} in place of local $C^{1,1}$ containment.

\begin{lem}\label{l:carried}
If the plaques lie in a $C^{1,\alpha}$ real hypersurface for some
$0<\alpha\le1$, then the first-order expansion in~\eqref{e:motion}
has remainder $O(|t-s|^{1+\alpha})$ for this $\alpha$. In particular,
$C^{1,1}$ containment gives a quadratic remainder and hence
\eqref{e:motion} for every $0<\alpha<1$.
\end{lem}
\begin{proof}
After rotating $w$, write the hypersurface as
$\operatorname{Im}w=\rho(z,\operatorname{Re}w)$.
Set $v_t=\operatorname{Re}\phi(\cdot,t)$ and, for $t\ne s$,
\begin{equation}\label{e:secant}
 d_{st}(z)=\int_0^1\rho_v\big(z,v_s+\theta(v_t-v_s)\big)\,d\theta .
\end{equation}
Then $\phi(z,t)-\phi(z,s)=(v_t-v_s)(1+\sqrt{-1}\,d_{st})$,
where $v_t-v_s$ has constant sign by disjointness.

Take the holomorphic logarithm
\[
 H_{st}(z)=\log\frac{\phi(z,t)-\phi(z,s)}{t-s},\qquad H_{st}(0)=0 .
\]
The sign cancels in the quotient, so
\begin{equation}\label{e:argument}
        \operatorname{Im}H_{st}(z)
            =\arctan d_{st}(z)-\arctan d_{st}(0).
\end{equation}
The Schwarz integral formula on lines through zero bounds
$|H_{st}|$ uniformly on a smaller ball. In particular
$|\phi(z,t)-\phi(z,s)|\asymp|t-s|$.

H\"older continuity gives $d_{st}(z)=\rho_v(z,v_s)+O(|t-s|^\alpha)$.
For $t,t'\ne s$, apply the Schwarz formula to $H_{st}-H_{st'}$.
By~\eqref{e:argument},
\begin{equation}\label{e:partners}
 \|H_{st}-H_{st'}\|_\infty
       \le C\big(|t-s|^\alpha+|t'-s|^\alpha\big).
\end{equation}
At an accumulation point $s$ set $u(\cdot,s)=\lim_{t'\to s}\exp H_{st'}$.
For isolated $s$ use $\exp H_{st'}$ with
$0<|t'-s|\le2\dist(s,T\setminus\{s\})$, or $1$ if $T=\{s\}$.

In both cases~\eqref{e:partners} gives
$\exp H_{st}=u(\cdot,s)+O(|t-s|^\alpha)$. The uniform bound on
$H_{st}$ gives $0<c\le|u|\le C$. Multiplication by $t-s$ gives
the asserted remainder. The construction of $u$ uses only the
secants, so the same $u$ works for every admissible exponent.
\end{proof}

Write $\cT$ for the plaque tangent bundle and
$\cN=T\mathcal X|_{\mathcal K}/\cT$ for the normal line.

\begin{lem}\label{l:coordinate}
Holomorphic changes of flow boxes preserve~\eqref{e:motion}.
On perfect transversals the frames $u(z,s)[\partial_w]$ of $\cN$
are continuous and holomorphic along plaques, with transition
factors constant on each plaque.
\end{lem}
\begin{proof}
Under $(\zeta,\eta)=(A,B)(z,w)$, let $z_s,z_t$ give the same
$\zeta$ on the two graphs. Evaluate derivatives on the first graph
over $z_s$ and put $J=A_z+A_w \phi_z$.

Bounded inverse derivatives give $z_t-z_s=O(|t-s|)$.
By Cauchy's formula $\phi_z(\cdot,t)-\phi_z(\cdot,s)=O(|t-s|)$.
Expanding $A$ gives
\begin{equation}\label{e:shift}
        z_t-z_s=-J^{-1}A_w u(z_s,s)(t-s)+O(|t-s|^{1+\alpha}).
\end{equation}
Substitution in $\eta$ gives
\begin{equation}\label{e:transport}
 \begin{aligned}
 \eta_t(\zeta)-\eta_s(\zeta)&=\beta\,u(z_s,s)(t-s)+O(|t-s|^{1+\alpha}),\\
 \beta&=B_w-(B_z+B_w \phi_z)J^{-1} A_w
     =\frac{\det D(A,B)}{\det J}.
 \end{aligned}
\end{equation}
At $\zeta=0$, \eqref{e:transport} gives the parameter change.
Dividing $\beta u$ by its value there gives the new coefficient,
uniformly when the changes, their inverses and $J^{-1}$ are
uniformly bounded. Modulo $\cT$ the vertical frame changes by
$\beta$, so only a constant factor on each plaque remains.

Interchanging $s$ and $t$ in~\eqref{e:motion} gives
$|u(z,s)-u(z,t)|\le C_\alpha|t-s|^\alpha$.
On perfect transversals the secants determine $u$ uniquely,
and Cauchy's formula gives continuity of its plaque derivatives.
\end{proof}

\begin{cor}\label{r:nonisolated}
A transversely accumulated compact leaf of a lamination satisfying
\eqref{e:motion} has holomorphically flat normal line. The same
holds for a compact regular leaf of a holomorphic foliation of
codimension one. On a smooth surface such a leaf $C$ has $C^2=0$.
\end{cor}
\begin{proof}
Accumulation propagates along the leaf. Hence the secants
determine $u$ uniquely at every point of the leaf, and the frame
changes in~\eqref{e:transport} are constant along its plaques.
For a holomorphic foliation use local first integrals. On a surface
$C^2=\deg N_{C/\mathcal X}=0$.
\end{proof}

\subsection{Compact leaves and minimal sets}

\begin{lem}\label{l:minimal}
Every leaf closure in a compact lamination contains a minimal
set. A minimal set without compact leaves has perfect transversals.
If it has interior, it fills a connected component of $\mathcal X$,
where~\eqref{e:motion} gives a regular holomorphic foliation.
\end{lem}
\begin{proof}
Leaf closures are saturated by continuity of plaques.
Nested compactness gives a minimal nonempty closed union of leaves
$\mathcal A$ in each closure. Since $\mathcal A$ is the closure
of each of its leaves, it is connected.

An isolated plaque makes its leaf open in $\mathcal A$.
Minimality forces the closed saturated complement to be empty.
The leaf topology then agrees with the subspace topology, so
the leaf is compact.

If $\mathcal A$ has interior, its boundary is a proper closed
saturated subset and hence empty. On the resulting open transverse
discs, \eqref{e:motion} gives complex differentiability in $t$.
Separate holomorphy makes the flow boxes holomorphic.
\end{proof}

\Needspace{7\baselineskip}
\begin{lem}\label{l:in-curve}
A leaf of a compact lamination by complex hypersurfaces is compact
if it lies in a closed analytic hypersurface of the ambient manifold.
\end{lem}
\begin{proof}
Suppose $L\subset D$, where $D$ is a closed analytic hypersurface.
Given a sequence in $L$, pass to a subsequence converging in the
lamination to $x\in D$. Its limiting plaque lies in $D$ by continuity.

Project along a line through $x$ avoiding the tangent cone of $D$.
The limiting plaque and, by $C^1$ convergence, the nearby plaques
are graphs on a common smaller box. The line meets $D$ in only
finitely many points there, so only finitely many of these graphs
lie in $D$. A further subsequence lies in one plaque and converges
in the leaf topology.
\end{proof}

\subsection{Curvature along the leaves}

Let $\mathcal A$ be a compact minimal lamination without compact
leaves in a complex surface $W$, satisfying~\eqref{e:motion}.
We use measures on $\mathcal A$ to construct metrics of positive
plaque curvature. For related results on directed $dd^c$-closed
currents and foliated cycles, see Dinh, Nguy\^en and
Sibony~\cite[Theorem~1.2]{DNS} and Kaufmann~\cite[Corollary~1.2]{Ka}.

Leafwise smoothness means continuity of all plaque derivatives.
In a leafwise holomorphic frame of length $h$ the curvature is
$-\sqrt{-1}\,\partial\db\log h^2$.

\begin{lem}\label{l:separate}
Fix a Hermitian form $\omega$ and write
$\sqrt{-1}\,\partial\db v=(Pv)\omega$ along the plaques.
Let $k\omega$ be the curvature of a leafwise smooth metric on a
line bundle over $\mathcal A$. If the bundle has no metric of strictly
positive plaque curvature, there is a probability measure $\mu$ on
$\mathcal A$ such that
\begin{equation}\label{e:separate}
        \int_{\mathcal A} Pv\,d\mu=0\quad\text{for all leafwise smooth }v,
        \qquad \int_{\mathcal A} k\,d\mu\le0 .
\end{equation}
Its conditional measures on plaques are absolutely continuous.
\end{lem}
\begin{proof}
Multiplying the squared length by $e^{-v}$ changes $k$ to $k+Pv$.
By hypothesis this affine space misses the open positive cone in
$C(\mathcal A,\R)$. Hahn--Banach separation gives a nonzero positive
functional vanishing on the range of $P$ and nonpositive on $k$.
Normalize its representing measure to have mass one.

In a box write $P=a^{-1}\Delta_z$ with $a>0$. Disintegrate $\mu$
over the transversal. Testing~\eqref{e:separate} with $v(z,t)=
\varphi(z)\psi(t)$ of compact support gives
\[
     \int \Delta_z\varphi\, a^{-1}\,d\mu_t=0
                  \quad\text{for almost every }t .
\]
Taking a countable dense family of tests gives a common set of
full transverse measure. Weyl's lemma then identifies
$a^{-1}\mu_t$ with a harmonic density on almost every plaque.
\end{proof}

\begin{lem}\label{l:big}
If $W$ is smooth projective and $-K_W$ is big, then
$\det TW|_{\mathcal A}$ has a leafwise smooth metric of strictly positive
plaque curvature.
\end{lem}
\begin{proof}
Write $-mK_W=A+G$ with $A$ ample and $G$ effective.
Use a positive metric on $A$ and a smooth one on $\OO(G)$,
with curvature coefficients $k_A,k_G$. If $-mK_W|_{\mathcal A}$ admits no
positive metric, take $\mu$ as in Lemma~\ref{l:separate} for
$k=k_A+k_G$.

No plaque lies in $G$, by analytic continuation and
Lemma~\ref{l:in-curve}. Hence $G$ meets plaques in discrete sets,
so $\mu(G)=0$. For the squared length $u$ of the canonical
section of $\OO(G)$ we have $P\log u=-k_G$ off $G$. Hence on
all plaques, by continuity,
\begin{equation}\label{e:divisor}
            P\log(u+\delta)\ge-\frac{u}{u+\delta}\,k_G
                          \qquad(\delta>0).
\end{equation}
Integrate~\eqref{e:divisor} and let $\delta\downarrow0$. By
\eqref{e:separate} and dominated convergence,
\[
       0\ge\int_{\mathcal A}(k_A+k_G)\,d\mu\ge\int_{\mathcal A} k_A\,d\mu>0 .
\]
Taking the $m$th root of the resulting positive metric on
$-mK_W|_{\mathcal A}$ gives one on $\det TW|_{\mathcal A}$.
\end{proof}

\begin{lem}\label{l:hyperbolic}
If $\det TW|_{\mathcal A}$ has a leafwise smooth metric of strictly positive
plaque curvature, every leaf is hyperbolic and $\cN$ admits a
leafwise smooth metric of strictly positive plaque curvature.
\end{lem}
\begin{proof}
A spherical leaf would be compact. If a leaf were covered by
$\CC$, Candel~\cite[Theorem~4.3]{Candel} would give a nonzero
positive invariant transverse measure $\nu$ with
$\chi(\mathcal A,\nu)=0$. See also Deroin and
Dupont~\cite[\S3]{DD} for an argument using Ahlfors currents.

Let $T_\nu$ be the closed current obtained by integrating on plaques
and then against $\nu$ \cite[\S\S2.1--2.2]{Candel}. Choose a
leafwise smooth tangent metric and give $\cN$ the quotient metric
from $\det TW|_{\mathcal A}=\cT\otimes\cN$. Denote curvatures by $\Theta$.

The transition factors in Lemma~\ref{l:coordinate} are constant
on plaques. Thus the local normal lengths $h$ define a global
leafwise form $\db\log h^2$. Stokes' theorem in flow boxes gives
\[
   T_\nu(\Theta_{\cN})=-\sqrt{-1}\,T_\nu\big(d(\db\log h^2)\big)=0 ,
\]
since the terms from differentiating the partition of unity cancel.
The leafwise Gauss--Bonnet formula gives
\begin{equation}\label{e:euler-measure}
  2\pi\chi(\mathcal A,\nu)=T_\nu(\Theta_{\cT})
                       =T_\nu(\Theta_{\det TW})>0 .
\end{equation}
The contradiction shows that every leaf is hyperbolic.

Give $\cT$ the Poincar\'e metric of curvature $-1$.
It is leafwise smooth by Candel~\cite[Theorem~4.14]{Candel}.
The induced quotient metric has
$\Theta_{\cN}=\Theta_{\det TW}-\Theta_{\cT}>0$.
\end{proof}

\section{Holomorphic extension of the tangent lines}\label{sec:jets}

Let $\mathcal A$ be a compact minimal lamination without compact
leaves in a complex surface $W$. Assume~\eqref{e:motion} and
fix a leafwise smooth metric of strictly positive plaque curvature
on $\det TW|_{\mathcal A}$. The contraction argument
in~\cite[\S7]{AdData} starts with smooth transverse jets. Here we
construct the higher coefficients of the plaque slope from
first-order data on a perfect transversal by estimating the
oscillation of divided differences.

\subsection{Coordinates and the change of slope}

Use the metrics on $\cT$ and $\cN$ from Lemma~\ref{l:hyperbolic}.
At $x\in \mathcal A$ take coordinates $(z,w)$ centered at $x$ with central
plaque $w=0$. Along this plaque write
\[
       a_x=\|\partial_z\|,\qquad b_x=\|[\partial_w]\|,\qquad
       d_x=a_xb_x=\|\partial_z\wedge\partial_w\| .
\]

\begin{lem}\label{l:charts}
There are coordinates of common size and constants $c,R>0$ such
that for $|z|\le2R$,
\begin{equation}\label{e:frame}
 a_x(z)=(1-|z|^2/4)^{-1},\qquad
 b_x(0)=1,\qquad d_x(z)\le e^{-c|z|^2}.
\end{equation}
The plaques $w=\phi_x(z,t)$ satisfy, uniformly for small $t$,
\begin{equation}\label{e:vertical}
 \phi_x(0,t)=t,\quad \phi_x(z,0)=0,\quad
 |\phi_x(z,t)|\asymp|t|,\quad |(\phi_x)_z(z,t)|\le C|t|.
\end{equation}
\end{lem}
\begin{proof}
Use a universal covering of the leaf by the disc of radius two
centered over $x$. The covering coordinate gives $a_x$
in~\eqref{e:frame}. Choose finitely many nested flow boxes whose
innermost boxes cover $\mathcal A$. On the intermediate boxes
the plaques lift univalently to the disc. Continuity of the
Poincar\'e metric bounds the derivatives at the centers above
and away from zero. Koebe's theorems give uniform domains and
bounds for the maps and their inverses.

Extend $z$ by the graph projection and subtract the central graph
from $w$. Rescale the vertical frame by the exponential of a
holomorphic polynomial of degree at most two to normalize $b_x(0)$
and cancel the harmonic terms through order two in $\log d_x$.
Then
\[
   \log d_x(z)=(\partial_z\partial_{\bar z}\log d_x)(0)|z|^2
                   +O(|z|^3).
\]
Positive curvature bounds the coefficient above by $-2c<0$.
The uniform plaque derivative bounds give~\eqref{e:frame} on a
common disc of radius $2R$. Lemma~\ref{l:coordinate} gives
$|\phi_x(z,t)|\asymp|t|$, and Cauchy's formula gives the
derivative bound in~\eqref{e:vertical}.
\end{proof}

Define the slope by $g_x(z,\phi_x(z,t))=(\phi_x)_z(z,t)$. Applying
Cauchy's formula to~\eqref{e:motion} at $s=0$ gives
\begin{equation}\label{e:start}
  g_x(z,w)=c_{x,1}(z)w+O_\eps(|w|^{2-\eps}),\qquad
  c_{x,1}(z)=\frac{\partial_z u_x(z,0)}{u_x(z,0)}
                    \quad(0<\eps<1).
\end{equation}

On the intermediate boxes the coordinate changes and their inverses
have uniformly bounded first derivatives. Shrink $R$ and then the
transverse radius so that for $|z|=R$ and $|w|$ small the plaque
through $(z,w)$ is a graph over the full disc of radius $R$ in
the charts centered at $x$ and at $p=(z,0)$.

Write $(\zeta(w),\eta(w))$ for the coordinates of $(z,w)$ in
the chart at $p$. Denote the slope in this chart by $v$ and
its expression in the chart at $x$ by $\Phi(w,v)$.

\begin{lem}\label{l:slope}
On a common bidisc $\Phi$ is holomorphic and bounded. There are
$0<\gamma,\theta<1$ such that
\begin{align}
 |\eta(w)|&\le\gamma|w|,\qquad |\zeta(w)|<R/2,\label{e:shrink}\\
 |\Phi(w,v)-\Phi(w,v')|\left|\frac{\eta(w)}{w}\right|^s
       &\le\theta |v-v'|\qquad(s\ge2).\label{e:theta}
\end{align}
Moreover, if $w=\phi_x(z,t)$ and $\eta(w)=\phi_p(\zeta(w),t')$, then
\begin{equation}\label{e:actual}
 g_x(z,w)=\Phi\big(w,g_p(\zeta(w),\eta(w))\big),\qquad
 C_0^{-1}|t|\le |t'|\le C_0|t|
\end{equation}
for a uniform $C_0\ge1$.
\end{lem}
\begin{proof}
Since the central plaque is horizontal in both charts, the
differential at $p$ and the expansions along the vertical line are
\begin{equation}\label{e:change}
 \begin{pmatrix}\lambda&\mu\\0&\beta\end{pmatrix},
 \qquad |\lambda|=a_x(z),\quad |\beta|=b_x(z),\quad
 \zeta(w)=O(w),\quad \eta(w)=\beta w+O(w^2).
\end{equation}
If $(A,B)$ is the inverse change, then
\begin{equation}\label{e:slope}
       \Phi(w,v)=
       \left.\frac{B_{\zeta}+B_{\eta}v}{A_{\zeta}+A_{\eta}v}\right|_{(\zeta(w),\eta(w))}.
\end{equation}
The denominator stays away from zero on a uniform bidisc by
Lemma~\ref{l:charts}. At the origin $\Phi_v=\lambda/\beta$, so
\begin{equation}\label{e:multiplier}
          |\Phi_v(0,0)\beta^j|
            =a_x(z)b_x(z)^{j-1}=d_x(z)b_x(z)^{j-2}.
\end{equation}
On $|z|=R$, \eqref{e:frame} gives
$b_x(z)\le d_x(z)\le e^{-cR^2}<1$. On a smaller uniform bidisc,
$|\eta(w)/w|\le\gamma<1$ and
$|\Phi_v(w,v)|\,|\eta(w)/w|^2\le\theta<1$.
Integrating in $v$ gives~\eqref{e:theta} for all $s\ge2$.

The chain rule gives the slope identity in~\eqref{e:actual}.
Since $|\beta|$ is bounded away from zero, \eqref{e:change}
and~\eqref{e:vertical} give $|t'|\asymp|\eta(w)|\asymp|w|\asymp|t|$.
\end{proof}

\subsection{Construction of the transverse coefficients}

We construct, on the plaques, the expansions
\begin{equation}\label{e:induction}
 g_x(z,w)=P_{x,j}(z,w)+o(|w|^j),\qquad
 P_{x,j}(z,w)=\sum_{k=1}^j c_{x,k}(z)w^k .
\end{equation}
For each $j$ the estimate is uniform in $x$ and $|z|\le R$.
The coefficients are holomorphic in $z$, continuous up to the
boundary and uniformly bounded in $x$. The case $j=1$ follows
from~\eqref{e:start}.

Fix $j\ge2$ and assume~\eqref{e:induction} through order $j-1$.
On $|z|=R$ set
\begin{equation}\label{e:H}
 H_{x,p}(w)=\Phi\big(w,P_{p,j-1}(\zeta(w),\eta(w))\big),\qquad
                          h_{x,p,j}=[w^j]H_{x,p}.
\end{equation}

Write $E_x=g_x-P_{x,j-1}$.

\begin{lem}\label{l:gainstep}
For $2\le s\le j$ and $\nu>0$ with $\theta C_0^\nu<1$, the
uniform bound $E_x=O(|w|^{s-\nu})$ implies $E_x=O(|w|^s)$ on
the plaques over $|z|\le R$.
\end{lem}
\begin{proof}
For fixed $j$, $H_{x,p}$ is holomorphic and uniformly bounded
on a common disc. Fix $z$ on $|z|=R$ and take $t_n\ne0$ with $t_n\to0$.
For $w=\phi_x(z,t_n)$ apply~\eqref{e:induction} at $(z,w)$ in the
chart at $x$ and at $(\zeta(w),\eta(w))$ in the chart at $p$.
Since $|\eta(w)|\asymp|w|$, \eqref{e:actual} gives
$H_{x,p}(w)-P_{x,j-1}(z,w)=o(|w|^{j-1})$ along this sequence.
Holomorphy in $w$ forces all coefficients below order $j$ to
vanish. Thus
\begin{equation}\label{e:tail}
 H_{x,p}(w)-P_{x,j-1}(z,w)=h_{x,p,j}w^j+O_j(|w|^{j+1}).
\end{equation}
For $2\le s\le j$, subtract~\eqref{e:H} from the slope
identity in~\eqref{e:actual} and use~\eqref{e:theta}. On $|z|=R$,
\begin{equation}\label{e:step}
 \frac{|E_x(z,w)|}{|w|^s}
      \le C_j |w|^{j-s}
             +\theta\frac{|E_p(\zeta(w),\eta(w))|}{|\eta(w)|^s}.
\end{equation}
Choose $r>0$ within the common transverse radius. For $|w|\le r$,
\eqref{e:shrink} gives $|\eta(w)|\le\gamma r<r$. For $\delta>0$ put
\begin{equation}\label{e:regularized}
 S_\delta=\sup_{\substack{x,\ |z|\le R,\ t\\0<|w|=|\phi_x(z,t)|\le r}}
       \frac{|E_x(z,w)|}{|w|^s(1+\delta|t|^{-\nu})}.
\end{equation}
The hypothesis and $|w|\asymp|t|$ give $S_\delta<\infty$.
Fix $x$ and $t\ne0$. On each component of
$\{|z|<R,\ |\phi_x(z,t)|<r\}$ the logarithm of the quotient
is subharmonic, since $w$ never vanishes and the regularizing
factor is constant on the plaque.

On $|w|=r$ the quotient is bounded independently of $\delta$.
On $|z|=R$ use~\eqref{e:actual} and~\eqref{e:step}. Then
\[
 \frac{1+\delta |t'|^{-\nu}}{1+\delta |t|^{-\nu}}\le C_0^\nu ,
 \qquad S_\delta\le C'_j+\theta C_0^\nu S_\delta ,
\]
where the second inequality follows by the maximum principle.
Since $\theta C_0^\nu<1$, letting $\delta\downarrow0$ gives
$E_x=O(|w|^s)$.
\end{proof}

\begin{lem}\label{l:gain}
The quotients
\begin{equation}\label{e:quotient}
       Q_{x,j}(z,t)=\frac{E_x(z,\phi_x(z,t))}{\phi_x(z,t)^j}
\end{equation}
are uniformly bounded for $|z|\le R$ and small $|t|>0$.
\end{lem}
\begin{proof}
For $j=2$, first fix the charts and the constants $\theta<1$
and $C_0\ge1$ of Lemma~\ref{l:slope}. Choose $0<\nu<1$ so small
that $\theta C_0^\nu<1$. We may now use~\eqref{e:motion} with
$\alpha=1-\nu$. Thus~\eqref{e:start} with $\eps=\nu$ gives
$E_x=O(|w|^{2-\nu})$, and Lemma~\ref{l:gainstep} gives
$E_x=O(|w|^2)$.

For $j\ge3$ choose an integer $k$ with $\theta C_0^{1/k}<1$.
Starting from~\eqref{e:induction} at order $j-1$, apply
Lemma~\ref{l:gainstep} with $\nu=1/k$ and $s=j-1+i/k$ for
$i=1,\ldots,k$. The last step gives $E_x=O(|w|^j)$.
\end{proof}

\begin{lem}\label{l:osc}
As $t\to0$ in its transversal, $Q_{x,j}(z,t)$ converges uniformly
in $x,z$ to a coefficient $c_{x,j}(z)$. At $|z|=R$,
\begin{equation}\label{e:boundary}
       c_{x,j}(z)=h_{x,p,j}+\Phi_v(0,0)\beta^j c_{p,j}(0).
\end{equation}
\end{lem}
\begin{proof}
At $(\zeta(w),\eta(w))$ both $g_p$ and $P_{p,j-1}$ are $O_j(|w|)$.
The divided difference of $\Phi(w,\cdot)$ between these slopes,
interpreted as a derivative when they coincide, is therefore
$\Phi_v(0,0)+O_j(|w|)$. By Lemma~\ref{l:gain} and Cauchy's estimate,
\[
        Q_{p,j}(\zeta(w),t')=Q_{p,j}(0,t')+O_j(|w|).
\]
Subtract~\eqref{e:H} from~\eqref{e:actual} and divide by $w^j$.
Using~\eqref{e:tail} and $\eta(w)/w=\beta+O(w)$ gives
\begin{equation}\label{e:osc}
 Q_{x,j}(z,t)=h_{x,p,j}
        +\Phi_v(0,0)\beta^j Q_{p,j}(0,t')+O_j(|t|).
\end{equation}

Let $\Omega(r)$ be the supremum of
$|Q_{x,j}(z,t)-Q_{x,j}(z,s)|$ over $x$, $|z|\le R$ and
$0<|s|,|t|\le r$ in the same transversal. By the maximum
principle we may take $|z|=R$. In~\eqref{e:osc} the two
quotients then have the same center $p$, so $h_{x,p,j}$
cancels. Both new parameters have modulus at most $C_0r$.
Thus~\eqref{e:multiplier} and~\eqref{e:theta} give
\begin{equation}\label{e:osc-bound}
            \Omega(r)\le\theta\Omega(C_0r)+C_jr .
\end{equation}
Since $\Omega$ is bounded by Lemma~\ref{l:gain} and monotone,
its limit $\Omega_0$ at zero satisfies $\Omega_0\le\theta\Omega_0$.
Thus $\Omega_0=0$. Each transversal accumulates at zero, so the
quotients converge uniformly to $c_{x,j}$, holomorphic on the
disc and continuous on its closure. Passing to the limit
in~\eqref{e:osc} gives~\eqref{e:boundary}.
\end{proof}

\subsection{The holomorphic germ}

\begin{lem}\label{l:converge}
The series $G_x(z,w)=\sum_{j\ge1}c_{x,j}(z)w^j$ converges
uniformly for $|z|\le R$ and $|w|\le\rho/2$ for some $\rho>0$
independent of $x$.
\end{lem}
\begin{proof}
Put $M_j=\sup_{x,|z|\le R}|c_{x,j}(z)|$.
Choose $1<\sigma<1/\gamma$ and $B>0$ so small that
$B\sum_{k\ge1}(\sigma\gamma)^k$ is less than the $v$-radius in
Lemma~\ref{l:slope}. We prove that $M_j\le B\rho^{-j}$ for a
common $\rho>0$.

Assume the bound for $k<j$. On $|w|\le\sigma\rho$ within the
coordinate domain, \eqref{e:shrink} gives
\[
       |P_{p,j-1}(\zeta(w),\eta(w))|
             \le B\sum_{k=1}^{j-1}(\sigma\gamma)^k .
\]
Consequently $|H_{x,p}|\le C$ independently of $j,\rho$.
Cauchy's estimate for $h_{x,p,j}$, \eqref{e:boundary} and the
maximum principle give
\begin{equation}\label{e:majorant}
                 (1-\theta)M_j\le C(\sigma\rho)^{-j}.
\end{equation}
Choose $j_0\ge2$ so that $C\sigma^{-j}\le(1-\theta)B$ for
$j\ge j_0$. Decrease $\rho$ to cover the finitely many orders
$j<j_0$. Induction using~\eqref{e:majorant} gives $M_j\le B\rho^{-j}$
for all $j$. The series is then dominated by $\sum_j B2^{-j}$
on $|w|\le\rho/2$.
\end{proof}

\begin{lem}\label{l:flat}
On a smaller bidisc independent of $x$, the sum $G_x$ agrees with
$g_x$ on every plaque of $\mathcal A$.
\end{lem}
\begin{proof}
By Lemma~\ref{l:converge} the sum is continuous up to $|z|=R$.
For $|z|=R$ the two sides of the slope identity agree at each
order by~\eqref{e:start}, \eqref{e:actual} and~\eqref{e:boundary}.
Convergence gives
\[
           G_x(z,w)=\Phi\big(w,G_p(\zeta(w),\eta(w))\big).
\]
By uniform convergence choose $0<r<\rho/2$, independent of $j$,
so that this identity and Lemma~\ref{l:slope} hold on $|w|\le r$.

Put $E_x=g_x-G_x$. For each $j\ge2$ the quantity
\[
 S_j=\sup_{\substack{x,\ |z|\le R,\ t\\0<|w|=|\phi_x(z,t)|\le r}}
                     \frac{|E_x(z,w)|}{|w|^j}
\]
is finite by~\eqref{e:induction} near zero and boundedness of
both slopes on the remaining annulus.

At $|z|=R$, subtract the two slope identities and use
\eqref{e:theta} to bound the quotient by $\theta S_j$.
On $|w|=r$ the bound is $Cr^{-j}$ with $C$ independent of $j$.
The plaque maximum principle gives
\begin{equation}\label{e:fixed-radius}
 S_j\le\max\{\theta S_j,Cr^{-j}\},\qquad
 |E_x(z,w)|\le C(|w|/r)^j .
\end{equation}
Letting $j\to\infty$ in~\eqref{e:fixed-radius} gives
$G_x=g_x$ on the plaques for $|w|<r$.
\end{proof}

\begin{thm}\label{t:analytic}
Let $\mathcal A$ be a compact minimal lamination without compact leaves in a
complex surface $W$. Assume~\eqref{e:motion} and suppose that
$\det TW|_{\mathcal A}$ admits a leafwise smooth metric of strictly positive
plaque curvature. The tangent lines of $\mathcal A$ extend to a unique germ
of a nonsingular holomorphic foliation along $\mathcal A$.
\end{thm}
\begin{proof}
By Lemma~\ref{l:flat} the fields $\partial_z+G_x\partial_w$
span the plaque tangent lines on $\mathcal A$. In a common flow
box the determinant of two such fields vanishes on the plaques.
For fixed $z$ its zeros in $w$ accumulate at each plaque point
because the transversal is perfect. The identity theorem gives
agreement throughout a smaller box.

Take a finite cover by relatively compact subboxes. On their
overlaps the closures of the disagreement sets miss $\mathcal A$.
Removing those closures gives a holomorphic line field near
$\mathcal A$, hence a nonsingular foliation. The same identity
theorem gives uniqueness of its germ.
\end{proof}

\subsection{Extension across the complement}

Brunella~\cite[Proposition~3.1]{Br} constructed an exhaustion
from a normal metric positive in all directions. Here positivity
along the plaques suffices. For convexity of complements of
real analytic Levi-flats and of thin limit sets, see Canales
Gonz\'alez~\cite[Theorem~4.1]{CG} and Deroin, Dupont and
Kleptsyn~\cite[Theorem~1.1]{DDK}, respectively.

Let $W$ be a smooth projective surface and $\mathcal A\subsetneq W$
a compact connected union of leaves of a regular holomorphic
foliation defined near $\mathcal A$. Suppose $N|_{\mathcal A}$, its
normal line, admits a leafwise smooth metric of strictly positive
plaque curvature.

\begin{lem}\label{l:localpsh}
There is a smooth metric on $N$ near $\mathcal A$ with the
following property. In a flow box with first integral $t$ and
$\mathcal A=\{t\in T\}$, put $h=\|[\partial_t]\|$ and
$\delta=\dist(t,T)$. The formulas
\begin{equation}\label{e:distance}
                  v=-\log(h\delta),\qquad u=v+e^{-v}
\end{equation}
define a continuous strictly plurisubharmonic function $u$ on the
complement near $\mathcal A$ in that box, with a uniform positive
Levi bound on smaller boxes.
\end{lem}
\begin{proof}
Write the given normal metric as $e^\varphi$ times a smooth
background metric. Interpolate finitely many transverse samples
of $\varphi$ by a smooth partition of unity on each transverse
disc. Continuity of plaque derivatives gives approximation in
plaque $C^2$. Patching by an ambient partition of unity preserves
positive tangential curvature for sufficiently close approximations.

For $s\in T$ replace $\delta$ in~\eqref{e:distance} by $|t-s|$
and denote the resulting functions by $v_s,u_s$. Off $T$,
\begin{equation}\label{e:levi}
 \sqrt{-1}\,\partial\db u_s
  =(1-e^{-v_s})\sqrt{-1}\,\partial\db(-\log h)
     +e^{-v_s}\sqrt{-1}\,\partial v_s\wedge\db v_s .
\end{equation}
The first term has a uniformly positive tangential entry for
small $|t-s|$. Since
\[
 (v_s)_t=-\frac1{2(t-s)}+O(1),\qquad
 (v_s)_z=O(1),\qquad e^{-v_s}\asymp|t-s|,
\]
the mixed entries stay bounded and the transverse entry is at
least $c/|t-s|$. This gives a uniform positive Levi bound.

As $v+e^{-v}$ increases for $v>0$, $u$ is locally the continuous
maximum of the $u_s$ over a compact set of nearby parameters.
The same Levi bound holds for $u$ by subtracting a small positive
quadratic form before taking the maximum.
\end{proof}

\begin{lem}\label{l:convex}
Under these hypotheses $W\setminus \mathcal A$ admits a continuous exhaustion
strictly plurisubharmonic outside a compact set.
\end{lem}
\begin{proof}
Take the functions of Lemma~\ref{l:localpsh}. On an overlap
$t'=G(t)$ we have $h'=h/|G'(t)|$. Taylor expansion
at a nearest point of $T$, first for $G$ and then for $G^{-1}$,
gives
\begin{equation}\label{e:overlap}
       \delta'(G(t))=|G'(t)|\delta(t)(1+O(\delta(t))).
\end{equation}
Here both nearest points lie in the overlap on smaller boxes
near $\mathcal A$. Thus $u_i-u_j=o(1)$ by~\eqref{e:distance}.

Choose a finite cover of $\mathcal A$ by boxes
$U_i''\Subset U_i'\Subset U_i$. On $U_i'$ subtract from $u_i$
a small multiple of a smooth cutoff, zero on $U_i''$ and one near
$\partial U_i'$. This preserves strict plurisubharmonicity.

Near $\mathcal A$ each term at the edge of a box is dominated by one from
some $U_j''$. The maximum thus glues and tends to infinity at $\mathcal A$.
Taking its maximum with a large constant extends it over the
compact remainder.
\end{proof}

\begin{prop}\label{p:exhaustion}
If in addition $H^1(W,\R)=0$, the foliation extends to a
singular holomorphic foliation on $W$,
regular along $\mathcal A$.
\end{prop}
\begin{proof}
Smooth the exhaustion of Lemma~\ref{l:convex} near the ends by
Richberg's theorem~\cite{Rich}.
Each component $D$ of $W\setminus\mathcal A$ is strongly
pseudoconvex, hence a modification of a Stein space
\cite[pp.~2425--2426]{CG}.

A compact analytic curve meeting a sufficiently high superlevel
would have an exhaustion maximum in the strictly plurisubharmonic
region. Thus all exceptional sets avoid a common neighborhood of $\mathcal A$.

Choose a connected neighborhood $\mathcal U$ of $\mathcal A$
in the domain of the foliation, avoiding all exceptional sets.
Since $H^1(W,\R)=0$, Mayer--Vietoris gives a surjection
\begin{equation}\label{e:mayer}
 H^0(\mathcal U,\R)\oplus H^0(W\setminus \mathcal A,\R)
                  \longrightarrow H^0(\mathcal U\setminus \mathcal A,\R).
\end{equation}
Each $D$ meets $\mathcal U$ since $\varnothing\ne\partial D
\subset\mathcal A$. Every function in the image is constant on
$\mathcal U\cap D$, so surjectivity forces this intersection to
be connected.

The compact set $D\setminus\mathcal U=\overline D\setminus\mathcal U$
contains the exceptional set of $D$. If it is nonempty,
Canales Gonz\'alez~\cite[Theorem~5.1]{CG} extends the foliation
from $\mathcal U\cap D$ to $D$. These extensions glue on $W$.
\end{proof}

\begin{cor}\label{c:big}
Let $W$ be a smooth projective surface with $-K_W$ big and
$H^1(W,\R)=0$. Every compact minimal lamination satisfying
\eqref{e:motion} and having no compact leaf is invariant under a
global holomorphic foliation regular along it.
\end{cor}
\begin{proof}
If $\mathcal A=W$, use Lemma~\ref{l:minimal}. Otherwise
$\mathcal A$ is connected by minimality. Lemma~\ref{l:big} and
Theorem~\ref{t:analytic} give a holomorphic foliation near $\mathcal A$.
Its normal line restricts to $\cN$. Lemma~\ref{l:hyperbolic} gives
the required positive normal metric, so Proposition~\ref{p:exhaustion}
extends the foliation to $W$.
\end{proof}

\section{The normal class on surfaces with quotient singularities}\label{sec:energy}

A proper compact minimal set without compact leaves forces
the normal class to have nonpositive square. We adapt the
transverse metric and curvature integral in~\cite[\S\S2--6]{AdData}
to surfaces with quotient singularities.

\subsection{The orbifold normal bundle}

Let $Y$ be a normal projective surface with quotient singularities
and $\F$ a holomorphic foliation by curves on $Y$. On $Y_{\reg}$
we take defining forms without common divisorial factors, so their
zeros are precisely $\sing\F$.

We use uniformizing balls $\widetilde U_0$ with finite groups
$G$ acting freely off the centers. For a top form $\alpha$
supported in $U_0=\widetilde U_0/G$ with lift $\widetilde\alpha$,
we normalize integration by
\[
              \int_{U_0}\alpha=\frac{1}{|G|}\int_{\widetilde U_0}
                                                 \widetilde\alpha .
\]

\begin{lem}\label{l:normal}
The defining forms determine an orbifold line bundle $N$ and a
section with isolated zeros
\begin{equation}\label{e:twisted}
                \xi\in H^0(Y,\Omega^1_{\rm orb}\otimes N).
\end{equation}
For a smooth connection $B$ on $N$ put $P_B=-\sqrt{-1}\,dB$
in local frames. Then
\begin{equation}\label{e:orb-int}
               \int_Y P_B^2=4\pi^2N^2 ,
\end{equation}
where $N^2$ denotes the self-intersection of the rational divisor
class of $N$.
\end{lem}
\begin{proof}
On each ball clear the poles of a lifted meromorphic defining
form and divide out common factors. Ratios of reduced forms and
their inverses extend over isolated points. The resulting units
give the cocycle for~\eqref{e:twisted}.

Choose $b$ divisible by the stabilizer orders. The stabilizer
acts trivially on the central fiber of $N^{\otimes b}$, so
averaging a local frame gives an invariant frame on a smaller
ball. Its transition functions descend, defining a line bundle
$\mathcal P_0$ on $Y$.

Our sign convention gives $b[P_B]=-2\pi c_1(\mathcal P_0)$.
Write $\mathcal P_0$ as the difference of two very ample bundles
and use their projective metrics. The integral of the curvature
square agrees with that on a resolution, since the exceptional
curves have measure zero.

Changing the connection changes the square by an exact form.
Stokes in the finite charts therefore gives
$\int_Y P_B^2=4\pi^2\mathcal P_0^2/b^2=4\pi^2N^2$.
\end{proof}

\begin{lem}\label{l:adapted}
For each compact set in $Y_{\reg}\setminus\sing\F$ there is a smooth
connection $B$ on $N$ with $P_B^2=0$ near that set.
\end{lem}
\begin{proof}
In a flow box with $\xi=dt\otimes e$ call a connection adapted
if its form in $e$ is a multiple of $dt$. Frame changes depend
only on $t$. A partition of unity therefore glues the local flat
connections to an adapted one near the compact set. Extend it
smoothly over $Y$. Locally,
\begin{equation}\label{e:adapted}
               B=b_0\,dt,\qquad P_B=-\sqrt{-1}\,db_0\wedge dt,\qquad
               P_B^2=0 .
\end{equation}
For a regular holomorphic foliation of codimension one, the
construction works globally in every dimension, so $c_1(N)^2=0$.
\end{proof}

Choose an orbifold K\"ahler metric $g$ by adding to a projective
form small multiples of $\sqrt{-1}\,\partial\db$ of invariant
squared radii cut off in disjoint uniformizing balls.
Write $dV$ for its volume form and $d\mu=dV/\Vol(Y)$.
In unitary coordinates we use
\[
 \omega_g=\frac{\sqrt{-1}}{2}\sum_j dz_j\wedge d\bar z_j,\qquad
 |dz_j|=1,\qquad
 \Delta v=\Div\nabla v=4\sum_j v_{j\bar j}.
\]
Real gradients and divergences use the Riemannian metric.

\subsection{Transverse Poincar\'e metrics}

Let $\mathcal A\subset Y_{\reg}\setminus\sing\F$ be a proper compact
minimal set without compact leaves. Set $U=Y\setminus \mathcal A$.
Write $\mathcal A=\{t\in T\}$ in a flow box $(z,t)$ with transverse disc
$D_t$. By Lemma~\ref{l:minimal}, $T$ is perfect and has empty
interior. On each component of $D_t\setminus T$ let $\lambda|dt|$
be the complete metric of curvature $-1$. Its logarithmic density
$\ell=\log\lambda$ satisfies
\begin{equation}\label{e:poincare}
              \Delta_t\ell=\lambda^2,\qquad
              \Delta\ell=|dt|_g^2\lambda^2 ,
\end{equation}
where $\Delta_t$ is the Euclidean Laplacian.

\begin{lem}\label{l:comparison}
As $t\to T$ the density $\lambda$ tends to infinity. For a change
$t'=G(t)$ with density $\lambda'$ in the second chart,
\begin{equation}\label{e:over-ratio}
 h=\log\frac{\lambda'(G(t))|G'(t)|}{\lambda(t)}=o(1),\qquad
                |\nabla_t h|=o(\lambda)
\end{equation}
uniformly on smaller charts.
\end{lem}
\begin{proof}
For $p\in T$ and $R>\operatorname{diam}D_t$, Schwarz--Pick applied
to the punctured disc of radius $R$ about $p$ gives
\begin{equation}\label{e:puncture}
              \lambda(t)\ge\frac{1}{|t-p|\log(R/|t-p|)} .
\end{equation}
Thus $\lambda(t)\to\infty$ at $p$. For $t_j\to p$, let
$\pi_j:\DD\to D_t\setminus T$ cover the component of $t_j$ with
$\pi_j(0)=t_j$. By normality and Hurwitz's theorem $\pi_j\to p$
locally uniformly. For $0<s<1$ and any neighborhood $D_*\subset D_t$
of $p$, eventually $\pi_j(s\DD)\subset D_*$. Schwarz--Pick gives
\[
        \lambda(t_j)\le \lambda_{D_*\setminus T}(t_j)
                       \le \lambda(t_j)/s .
\]
Restricting both charts to a common neighborhood and letting
$s\uparrow1$ proves $h=o(1)$.

By~\eqref{e:poincare},
\begin{equation}\label{e:over-eqn}
 \Delta_\zeta(h\circ\pi_j)=
             \frac{4(e^{2h\circ\pi_j}-1)}{(1-|\zeta|^2)^2}.
\end{equation}
Both $h\circ\pi_j$ and the right side tend uniformly to zero on
the half disc. An interior gradient estimate and
$|\pi_j'(0)|=2/\lambda(t_j)$ give~\eqref{e:over-ratio}.
\end{proof}

\begin{lem}\label{l:infinite}
Every disc about a point $p\in T$ in $D_t$ has infinite
Poincar\'e area off $T$.
\end{lem}
\begin{proof}
Suppose a disc about $p$ has finite area off $T$. Fubini and
Cauchy--Schwarz give finite length off $T$ on almost every
horizontal and vertical chord. A chord meeting both $T$ and its
complement would contain a complementary interval with an endpoint
in $T$ inside the disc. By~\eqref{e:puncture} the length up to
that endpoint is infinite.

On each interior rectangle the indicator of $T$ is constant on
almost every horizontal and vertical segment, hence constant
almost everywhere by Fubini. The open dense complement forces
this constant to be zero.

As $T$ is perfect, choose $p_j\in T$ with $r_j=|p_j-p|>0$,
$r_{j+1}<r_j/4$ and $3r_1$ smaller than the radius of the disc.
On $A_j=\{2r_j<|t-p|<3r_j\}$ comparison with the metric of
$\CC\setminus\{p,p_j\}$ and the change of variable
$(t-p)/(p_j-p)$ give
\[
 \lambda\ge c/r_j\quad\text{on }A_j\setminus T,\qquad
 \int_{A_j\setminus T}\lambda^2\,d\mathrm{area}\ge5\pi c^2 .
\]
The rescaled metric on $\CC\setminus\{0,1\}$ has a positive
minimum on $2\le|z|\le3$. Summing over the disjoint annuli
contradicts finite area.
\end{proof}

In a holomorphic frame $e$ write $\xi=\beta\otimes e$ and let
$L$ be the log length of $e$. Under $e'=ae$,
\[
         L'=L+\log|a|,\qquad \beta'=\beta/a .
\]
Thus $\Delta L$ and $e^{2L}|\beta|_g^2$ are global functions.

\begin{lem}\label{l:model}
There is a smooth metric of log length $L_0$ on $N|_U$ such that,
for
\begin{equation}\label{e:model}
 Q_0=\Delta L_0,\qquad E_0=e^{2L_0}|\beta|_g^2,\qquad
                       m=(1+E_0)^{1/2},
\end{equation}
we have in the frame $\xi=dt\otimes e$, as $t\to T$,
\begin{equation}\label{e:initial}
        L_0-\ell=o(1),\qquad m\asymp\lambda,\qquad
        E_0\to\infty,\qquad Q_0/E_0\to1 .
\end{equation}
Moreover $Q_0$ is bounded below and $\int_U Q_0\,d\mu=+\infty$.
\end{lem}
\begin{proof}
In boxes with $\xi=dt_i\otimes e_i$ use the metric with log
length $\ell_i$ in the frame $e_i$. Patch these log lengths by
a partition of unity $\chi_i$, using a smooth background metric
away from $\mathcal A$. Near $\mathcal A$, in a common frame,
$L_0=\ell+\sum_i\chi_i h_i$ with $h_i$ as in~\eqref{e:over-ratio}.
By~\eqref{e:poincare},
\[
 Q_0=|dt|_g^2\lambda^2\sum_i\chi_i e^{2h_i}
       +\sum_i\big(2\langle\nabla\chi_i,\nabla h_i\rangle
                         +h_i\Delta\chi_i\big).
\]
Lemma~\ref{l:comparison} gives $h_i=o(1)$ and makes the last
sum $o(\lambda)$. Thus $Q_0\sim E_0\sim |dt|_g^2\lambda^2$.
In particular $Q_0$ is positive near $\mathcal A$ and bounded
elsewhere. Lemma~\ref{l:infinite} gives $\int_U Q_0\,d\mu=+\infty$.
\end{proof}

\subsection{The metric equation and its estimates}

Put $\mathcal P(v)=\Delta v+Q_0-E_0e^{2v}$.

\begin{lem}\label{l:barriers}
There are bounded smooth functions $u_\pm$ on $U$ with
\begin{equation}\label{e:barriers}
       u_-\le0\le u_+,\qquad \mathcal P(u_-)\ge0\ge\mathcal P(u_+).
\end{equation}
\end{lem}
\begin{proof}
Rellich compactness in the finite charts gives the Poincar\'e
inequality on mean-zero functions on $Y$. The energy method then
solves $\Delta\psi=f$ for mean-zero data. Averaging test functions
gives the equation on full uniformizing balls, where standard
elliptic estimates apply~\cite[Chapters~6 and~9]{GT}.

Take $A>0$ with $f=Q_0-1+A>0$. By Lemma~\ref{l:model} there is
$\chi\in C_c^\infty(U)$ with $0\le\chi\le1$ and
$I=\int_U\chi f\,d\mu>A$. Solve on $Y$
\begin{equation}\label{e:lower}
                       \Delta\psi_-=A-(A/I)\chi f .
\end{equation}
Thus $\Delta\psi_-+Q_0=1+(1-A\chi/I)f\ge1$, and
$E_0/(\Delta\psi_-+Q_0)$ is bounded by~\eqref{e:initial}.

For $\psi_+$ prescribe $\Delta\psi_+=-Q_0-1$ near the zeros
of $\xi$, extending the data with compact support in $U$ and
correcting the mean by a bump away from the zeros. Then
$(\Delta\psi_++Q_0)/E_0$ is bounded above off the zeros.
The two ratio bounds allow a common $b_*>0$ large enough that
$u_\pm=\psi_\pm\pm b_*$ satisfy $u_-\le0\le u_+$ and
\[
 E_0e^{2u_-}\le\Delta\psi_-+Q_0,\qquad
 E_0e^{2u_+}\ge\Delta\psi_++Q_0 .\qedhere
\]
\end{proof}

\begin{lem}\label{l:solution}
There is a bounded smooth function $u$ on $U$ such that the metric
of log length $L=L_0+u$ satisfies
\begin{equation}\label{e:scalar}
                    \Delta L=e^{2L}|\beta|_g^2 .
\end{equation}
\end{lem}
\begin{proof}
Exhaust $U$ by $U_j\Subset U$ with smooth boundary in $Y_{\reg}$.
With the barriers of Lemma~\ref{l:barriers}, choose
$C_j>2\sup_{U_j}E_0e^{2u_+}$ and put $v_0=u_-$.
The energy method solves the successive Dirichlet problems
\begin{equation}\label{e:dirichlet}
 \begin{cases}
  (-\Delta+C_j)v_{k+1}=Q_0+C_jv_k-E_0e^{2v_k}&\text{in }U_j,\\
                 v_{k+1}=0&\text{on }\partial U_j .
 \end{cases}
\end{equation}
The right side is increasing in $v_k$ between the barriers.
Comparison on the covers gives $u_-\le v_k\le v_{k+1}\le u_+$.

For fixed $j$ the barriers bound the right side uniformly in
$L^\infty(U_j)$. Interior estimates on the uniformizing balls
and Dirichlet estimates near the smooth boundary give, in all
four real variables,
\[
 \|v_{k+1}\|_{W^{2,p}(U_j)}\le C(j,p)\qquad(4<p<\infty).
\]
For $0<\gamma<1-4/p$, compact embedding and monotonicity give the
same $C^{1,\gamma}(\overline U_j)$ limit $u_j$ for consecutive
iterates. Passing to the weak equation in~\eqref{e:dirichlet}
and applying elliptic regularity gives $\mathcal P(u_j)=0$ with
zero trace.

On compact subsets of $U$ the barriers bound $u_j$ and
$\Delta u_j$ independently of large $j$. Interior estimates give
a diagonal subsequence converging smoothly there to a solution
$u_-\le u\le u_+$ of $\mathcal P(u)=0$. Thus $L=L_0+u$
satisfies~\eqref{e:scalar}.
\end{proof}

In a flow box near $\mathcal A$ put $q=L-\ell$ and $q_j=L_0+u_j-\ell$.
All local $L^2$ estimates use ordinary volume on smaller boxes
off $\mathcal A$. Subtracting~\eqref{e:poincare} from~\eqref{e:scalar}
gives, for $v=q$ or $q_j$ on its domain,
\begin{equation}\label{e:q}
 -\Div(A_0\nabla v)+a\lambda^2 F(v)=0,\qquad F(v)=e^{2v}-1.
\end{equation}
Here $A_0$ is the inverse real metric matrix times the volume
density, and $a$ is $|dt|_g^2$ times that density. Both are smooth
and uniformly positive across $\mathcal A$.

\begin{lem}\label{l:qenergy}
We have $q\in L^\infty$ and $\nabla q,\lambda q\in L^2$.
\end{lem}
\begin{proof}
Equations~\eqref{e:initial} and~\eqref{e:barriers} bound $q_j$
uniformly. For an interior cutoff $\chi$ put
\[
 \delta_j=\sup_{\partial U_j\cap\supp\chi}|L_0-\ell|,
                    \qquad v_j=(\pm q_j-\delta_j)_+ .
\]
Take $\delta_j=0$ if the intersection is empty.
By~\eqref{e:initial}, $\delta_j\to0$. The zero trace of $u_j$
makes $\pm\chi^2v_j$ admissible in~\eqref{e:q}.
On $\{v_j>0\}$ we have $\pm F(q_j)\ge c v_j$.
Ellipticity and Young's inequality give
\begin{equation}\label{e:caccioppoli}
 \int_{U_j}\chi^2\big(|\nabla v_j|^2+\lambda^2v_j^2\big)
        \le C\int_{U_j}|\nabla\chi|^2v_j^2\le C' .
\end{equation}
Apply Fatou's lemma to~\eqref{e:caccioppoli} on $\{q>0\}$ and
$\{q<0\}$ separately. As $\nabla q=0$ almost everywhere on
$\{q=0\}$, we obtain $\nabla q,\lambda q\in L^2$.
\end{proof}

\begin{lem}\label{l:diffestimate}
Fix a real coordinate $s$ of $z$. The difference quotient
$w=\delta_hq$ satisfies, on nested boxes $B_1\Subset B_2$,
\begin{equation}\label{e:uniform-diff}
 \int_{B_1\cap U}(|\nabla w|^2+\lambda^2w^2)
       \le C\int_{B_2\cap U}(|\nabla q|^2+\lambda^2q^2+w^2)
\end{equation}
with $C$ independent of small $h\ne0$.
\end{lem}
\begin{proof}
Write $v_h$ for translation in $s$ and $\delta_hv=(v_h-v)/h$.
Since $\lambda$ depends only on $t$, differencing~\eqref{e:q} gives
\begin{equation}\label{e:diff}
 \begin{aligned}
 -\Div((A_0)_h\nabla w)+a_h\lambda^2 c_h w
    &=\Div((\delta_h A_0)\nabla q)-(\delta_h a)\lambda^2F(q),\\
 c_h&=\int_0^1 F'((1-\sigma)q+\sigma q_h)\,d\sigma .
 \end{aligned}
\end{equation}
Lemma~\ref{l:qenergy} gives $0<c\le c_h\le C$. Since plaque
translations preserve $T$ and $\lambda$, it also gives
$\nabla w,\lambda w\in L^2$ on smaller boxes off $\mathcal A$
for fixed $h\ne0$, with bounds of order $1/|h|$.

On component $j$ of $D_t\setminus T$, let $\theta_R$ decrease
linearly from one to zero as $j$ plus the Poincar\'e distance
from a fixed point increases from $R$ to $2R$. Then
$|\nabla\theta_R|\le\lambda/R$. Completeness gives compact
support in finitely many components.

Test~\eqref{e:diff} by $\chi^2\theta_R^2w$ for an interior cutoff
$\chi$. Terms containing $\nabla\theta_R$ are bounded by
\[
         \frac{C}{R}\big(\|\nabla w\|_2+\|\nabla q\|_2\big)
                             \|\lambda w\|_2 .
\]
For fixed $h$ this bound tends to zero as $R\to\infty$.
The coefficients $\delta_h A_0,\delta_h a$ are uniformly bounded.
Since $|F(q)|\le C|q|$, the last term of~\eqref{e:diff} contributes
at most $C\|\chi\lambda q\|_2\|\chi\lambda w\|_2$.

Young's inequality absorbs half the positive terms.
Taking $\chi=1$ on $B_1$ with support in $B_2$ gives
\eqref{e:uniform-diff} independently of $h$.
\end{proof}

\begin{cor}\label{l:energy}
For either real coordinate $s$ of the plaque variable $z$,
\begin{equation}\label{e:energies}
           \nabla\partial_s q,\quad \lambda\partial_s q\in L^2 .
\end{equation}
\end{cor}
\begin{proof}
Integrating $\partial_s q$ along plaque segments and applying
Cauchy--Schwarz bounds $\|\delta_hq\|_{L^2(B_2\cap U)}$ by
$\|\partial_s q\|_{L^2(B_3\cap U)}$ on a larger box $B_3$.
Lemma~\ref{l:qenergy} therefore bounds the right side
of~\eqref{e:uniform-diff} uniformly in $h$. Fatou's lemma
as $h\to0$ gives~\eqref{e:energies}.
\end{proof}

\par\Needspace{13\baselineskip}
\subsection{The curvature integral}

Use the metric of Lemma~\ref{l:solution}. In the frame
$\xi=\beta\otimes e$ put
\begin{equation}\label{e:forms}
 \begin{aligned}
 A&=2\partial L,\qquad P=-\sqrt{-1}\,dA=2\sqrt{-1}\,\partial\db L,\qquad
      D'\beta=\partial\beta+A\wedge\beta,\\
 \Psi&=\tfrac{\sqrt{-1}}{2}e^{2L}\beta\wedge\bar\beta,\qquad H=P-\Psi .
 \end{aligned}
\end{equation}

\begin{lem}\label{l:density}
The form $H$ is trace free and
\begin{equation}\label{e:density}
   \mathcal D:=P^2-2\sqrt{-1}\,\partial\db\Psi
        =-\big(|H|^2+4e^{2L}|D'\beta|^2\big)dV .
\end{equation}
\end{lem}
\begin{proof}
By~\eqref{e:scalar},
$\tr_g P=\Delta L=e^{2L}|\beta|_g^2=\tr_g\Psi$.
Choose a holomorphic frame with $\partial L=0$ at the point.
Holomorphy of $\beta$ gives
\[
 \begin{aligned}
 \partial\db(\beta\wedge\bar\beta)
       &=-\partial\beta\wedge\overline{\partial\beta},\\
 2\sqrt{-1}\,\partial\db\Psi
       &=2P\wedge\Psi+e^{2L}D'\beta\wedge\overline{D'\beta}.
 \end{aligned}
\]
Since $\Psi^2=0$ it follows that
$\mathcal D=H^2-e^{2L}D'\beta\wedge\overline{D'\beta}$.

In a unitary coframe $H=(\sqrt{-1}/2)\sum H_{j\bar k}\,
dz_j\wedge d\bar z_k$. The trace-free Hermitian matrix gives
$H^2=2\det(H_{j\bar k})\,dV=-|H|^2dV$. The factor four
in~\eqref{e:density} comes from
$dz_1\wedge dz_2\wedge d\bar z_1\wedge d\bar z_2=4dV$.
\end{proof}

Fix a smooth connection $B$ on $N$ over $Y$, adapted near
$\mathcal A$ as in~\eqref{e:adapted}, and let $m$ be the weight
in~\eqref{e:model}.

\begin{lem}\label{l:cancel}
There is a three-form $\Xi$ on $U$ with $d\Xi=\mathcal D-P_B^2$.
Near $\mathcal A$ it has the form
\begin{equation}\label{e:cancellation}
                      \Xi=-2\sqrt{-1}\,\eta\wedge H+\eta\wedge d\eta ,
\end{equation}
where $\eta$ is a $(1,0)$-form with $m\eta,d\eta\in L^2(U)$ and
$A-\eta$ is adapted near $\mathcal A$.
\end{lem}
\begin{proof}
In frames with $\beta=dt$, the plaque component of $A$ is
intrinsic since frame changes depend only on $t$. Near $\mathcal A$ this
component is $2q_z\,dz$. Lift it to a $(1,0)$-form $\eta$ by
a smooth splitting and cut off inside the regular neighborhood.

By~\eqref{e:initial}, Lemma~\ref{l:qenergy} and
Corollary~\ref{l:energy}, $m\eta,d\eta\in L^2(U)$.

Set $A_*=A-\eta$ and $P_*=-\sqrt{-1}\,dA_*=P+\sqrt{-1}\,d\eta$.
Then $A_*$ is adapted near $\mathcal A$. Define
\begin{equation}\label{e:primitive}
 \Xi=-\sqrt{-1}\,\eta\wedge(P+P_*)-\sqrt{-1}\,(A_*-B)\wedge(P_*+P_B)
                                      +2\sqrt{-1}\,\partial\Psi .
\end{equation}
The exterior derivatives of the first two terms are $P^2-P_*^2$ and $P_*^2-P_B^2$.
Since $d\partial\Psi=-\partial\db\Psi$, we obtain
$d\Xi=\mathcal D-P_B^2$.

Near $\mathcal A$ both factors in the middle term
of~\eqref{e:primitive} contain $dt$, and
$\partial\Psi=A\wedge\Psi=\eta\wedge\Psi$. Hence
\[
 \Xi=-\sqrt{-1}\,\eta\wedge(2P+\sqrt{-1}\,d\eta)
                +2\sqrt{-1}\,\eta\wedge\Psi
    =-2\sqrt{-1}\,\eta\wedge H+\eta\wedge d\eta .\qedhere
\]
\end{proof}

\begin{lem}\label{l:primitive}
The forms in Lemma~\ref{l:cancel} satisfy
\[
      \int_U|\mathcal D|<\infty,\qquad \int_U m|\Xi|\,dV<\infty .
\]
\end{lem}
\begin{proof}
As in the proof of Lemma~\ref{l:cancel}, $A_*=A-\eta$ is adapted
near $\mathcal A$. For a unit plaque vector $v$ of type $(1,0)$
and any $(1,0)$ vector $w$,
\[
 P_*(v,\bar w)=\Psi(v,\bar w)=0,\qquad
 H(v,\bar w)=-\sqrt{-1}\,d\eta(v,\bar w).
\]
In a unitary frame starting with $v$ this controls the first row
of $H$. Hermitian symmetry and zero trace control the other row.
Hence $|H|\le C|d\eta|$.

Since $D'\beta=\eta\wedge dt$ and $e^L\asymp m$ near $\mathcal A$,
\eqref{e:density} and~\eqref{e:cancellation} give
\[
 |\mathcal D|\le C\big(|d\eta|^2+m^2|\eta|^2\big)dV,\qquad
            m|\Xi|\le C m|\eta|\,|d\eta| .
\]
Both bounds are integrable by Lemma~\ref{l:cancel} and Cauchy--Schwarz.
\end{proof}

\par\Needspace{13\baselineskip}
\begin{thm}\label{t:sign}
Let $\F$ be a holomorphic foliation by curves on a normal projective
surface $Y$ with quotient singularities. If the regular locus
$Y_{\reg}\setminus\sing\F$ contains a proper compact minimal set
other than a compact leaf, then the normal class satisfies $N^2\le0$.
\end{thm}
\begin{proof}
The metric $m^2g$ is complete on each component of $U=Y\setminus \mathcal A$.
Indeed, a path of finite length escaping all compact subsets has
a $g$-limit in $\mathcal A$, since $m\ge1$ and $Y$ is compact.
Near the limit its transverse projection would have finite
$\lambda|dt|$-length by~\eqref{e:initial}, contrary to completeness.

Choose distance cutoffs $\zeta_R$ for $m^2g$ as in
Lemma~\ref{l:diffestimate}, with $|d\zeta_R|_g\le2m/R$.

For fixed $R$, mollification in the uniformizing balls, averaging
over the finite groups and a partition of unity approximate
$\zeta_R$ uniformly and in $W^{1,1}$ with common compact support
in $U$. Stokes' theorem passes to the limit since the lifted
forms are smooth there. The quotient points give no boundary terms.

Lemmas~\ref{l:cancel} and~\ref{l:primitive} give
\[
 \begin{aligned}
 \int_U\zeta_R P_B^2&=\int_U\zeta_R\mathcal D+
                              \int_U d\zeta_R\wedge\Xi ,\\
 \left|\int_U d\zeta_R\wedge\Xi\right|
                     &\le\frac2R\int_U m|\Xi|\,dV\longrightarrow0 .
 \end{aligned}
\]
Since $P_B^2=0$ near $\mathcal A$, dominated convergence and
\eqref{e:orb-int} give $4\pi^2 N^2=\int_U\mathcal D$.
Using~\eqref{e:density} we obtain
\begin{equation}\label{e:normal-square}
        -4\pi^2N^2=\int_U\big(|H|^2+4e^{2L}|D'\beta|^2\big)dV\ge0 .
\end{equation}
\end{proof}

\subsection{The case of equality}\label{sec:equality}

Suppose that $Y$ is smooth and that $\mathcal A$ is a proper compact
minimal set without compact leaves as in Theorem~\ref{t:sign}.
Every singular point $p$ of $\F$ lies in $U=Y\setminus\mathcal A$.
For a reduced local defining form $\beta$ we have $\beta(p)=0$,
so $D'\beta(p)=d\beta(p)$. If $d\beta(p)\ne0$ at even one such
point, the integrand in~\eqref{e:normal-square} is positive on a
neighborhood of $p$. Hence $N^2<0$. The equality case imposes
a stronger condition on the germ at every singular point.

\begin{prop}\label{p:equality}
Suppose $Y$ is smooth, $N^2=0$ and $\mathcal A\subsetneq Y$ is a
compact minimal set in $Y\setminus\sing\F$ without compact leaves.
Near every point of $U=Y\setminus\mathcal A$, including the
singular points of $\F$, there is a holomorphic map $f$ to the
unit disc such that
\[
                         df=h\beta
\]
for a nowhere vanishing holomorphic function $h$. The functions
$f$ can be chosen to differ on overlaps by automorphisms of the
disc.
\end{prop}
\begin{proof}
The integrand in~\eqref{e:normal-square} is continuous and
nonnegative. Hence $P=\Psi$ and $D'\beta=0$ throughout $U$.
On a coordinate ball about $p\in U$, write $\xi=\beta\otimes e$
as in~\eqref{e:forms} and put $C=e^{2L}\bar\beta$. Then
\begin{equation}\label{e:flat-system}
 dA=-\tfrac12\beta\wedge C,\qquad
 d\beta=-A\wedge\beta,\qquad dC=A\wedge C .
\end{equation}
The last identity follows by conjugating the second and using
$2\,dL=A+\bar A$. In matrix form, \eqref{e:flat-system} reads
\[
 \Theta=\tfrac12\begin{pmatrix} A&\beta\\ C&-A\end{pmatrix},
 \qquad d\Theta+\Theta\wedge\Theta=0 .
\]
The ball is simply connected, so the flat system
\[
 dG=G\Theta,\qquad
 G(p)=\operatorname{diag}\big(e^{L(p)/2},e^{-L(p)/2}\big)
\]
has a smooth solution. Since $\tr\Theta=0$, we have $\det G=1$.

Write $G=(w,v)$ in columns. The equation for the second column is
$2\,dv=w\beta-vA$. Its right hand side has type $(1,0)$, so $v$
is holomorphic. Since $v_2(p)\ne0$, on a smaller ball we may put
$f=v_1/v_2$. Then
\begin{equation}\label{e:unit-integral}
 df=\frac{v_2\,dv_1-v_1\,dv_2}{v_2^2}
   =\frac{\det G}{2v_2^2}\,\beta=\frac{\beta}{2v_2^2}.
\end{equation}
In particular, the factor in front of $\beta$ is a holomorphic
unit even at a zero of $\beta$.

Put $J=\operatorname{diag}(1,-1)$ and write $G^\dagger$ for the
conjugate transpose of $G$. The matrices $G^\dagger JG$ and
$\operatorname{diag}(e^L,-e^{-L})$ have the same value at $p$ and
both satisfy $dS=\Theta^\dagger S+S\Theta$. Indeed, the off-diagonal
terms for the diagonal matrix vanish since $C=e^{2L}\bar\beta$,
and the diagonal terms follow from $A+\bar A=2\,dL$.
Uniqueness along paths gives
\[
 G^\dagger JG=\operatorname{diag}(e^L,-e^{-L}),\qquad
 |v_2|^2-|v_1|^2=e^{-L}.
\]
Thus $|f|<1$ and~\eqref{e:unit-integral} gives
\[
                \frac{2|df|}{1-|f|^2}=e^L|\beta|.
\]

On a simply connected part of an overlap, let $e'=ae$ and
choose a square root of $a$. Put $B=\operatorname{diag}(\sqrt a,1/\sqrt a)$.
Since $\beta'=\beta/a$ and $L'=L+\log|a|$, we have
\[
              \Theta'=B^{-1}\Theta B+B^{-1}dB .
\]
Consequently $G'=KGB$ for a constant matrix $K$ of determinant
one. The two metric identities give $K^\dagger JK=J$.
Right multiplication by $B$ rescales the second column, while
left multiplication by $K$ acts on the ratio of its entries by
an automorphism of the disc. The two choices of square root give
the same automorphism, so it is constant on each connected
component of the overlap.
\end{proof}

\begin{cor}\label{c:integrating-factor}
Let $\F$ be a holomorphic foliation by curves on a smooth projective
surface $Y$ with normal bundle $N$. Suppose $N^2\ge0$ and that
at some singular point $p$ a reduced defining form $\beta$ admits
no holomorphic unit $h$ with $d(h\beta)=0$. Then every compact
minimal set in $Y\setminus\sing\F$ is a compact leaf.
In particular, the conclusion holds if $N^2\ge0$ and
$d\beta(p)\ne0$ at some singular point.
\end{cor}
\begin{proof}
A compact minimal set in the regular locus omits $p$. If it
contained no compact leaf, Theorem~\ref{t:sign} would give
$N^2\le0$, hence $N^2=0$. Proposition~\ref{p:equality} would
then supply such a unit at $p$. The last assertion follows from
$d(h\beta)(p)=h(p)\,d\beta(p)$.
\end{proof}

\begin{ex}\label{x:unit-obstruction}
Write $\beta=a\,dx+b\,dy$ near a singular point $p$.
If $d(h\beta)=0$ for a holomorphic unit $h$, then
\[
 b_x-a_y=(a h_y-b h_x)/h\in(a,b)\subset\OO_{Y,p}.
\]
Multiplying $\beta$ by a unit preserves this ideal membership.
The form $x^2\,dy-y^2\,dx$ has an isolated zero at the origin
and $d\beta(0)=0$, yet $2(x+y)\notin(x^2,y^2)$.

Membership in the ideal is only a necessary condition.
For $\beta=y(1+xy)\,dx+x\,dy$ we have
$b_x-a_y=-2xy\in(x,y)=(a,b)$. The equation $d(h\beta)=0$ becomes
\[
 (x\partial_x-y\partial_y)h-xy^2\partial_y h=2xyh.
\]
The coefficient of $xy$ on the left is zero, so $h(0)=0$.
Both germs satisfy the local hypothesis of
Corollary~\ref{c:integrating-factor}. See Example~\ref{x:branched}
for the role of that hypothesis.
\end{ex}

\section{Surfaces of Fano type}\label{sec:pencils}

On a surface $Y$ of Fano type, fix an effective $\mathbb Q$-divisor
$\Delta$ such that $(Y,\Delta)$ is Kawamata log terminal
\textup{(klt)} and $A=-(K_Y+\Delta)$ is ample. Then $Y$ is
$\mathbb Q$-factorial with quotient singularities
\cite[Chapter~4]{KM}. For a foliation $\F$ by curves with normal
class $N$, the tangent sequence gives $K_{\F}=K_Y+N$.

\subsection{Tangencies and contractions}

\begin{lem}\label{l:tangency}
On a projective surface with quotient singularities, every
irreducible curve $C$ not invariant under $\F$ satisfies
\begin{equation}\label{e:tangency}
                       (K_{\F}+C)\cdot C\ge0 .
\end{equation}
For such a curve with $C^2\le0$ on a surface of Fano type,
$N\cdot C>0$.
\end{lem}
\begin{proof}
Let $f$ be a reduced equation of $C$ and $v$ a local generator
of the saturated tangent sheaf. For units $a,u$ the identity
$(av)(uf)\equiv au\,v(f)\pmod f$ makes $v(f)$ modulo $f$ a
generically nonzero section of $\OO_Y(K_{\F}+C)|_C$ on $Y_{\reg}$.

On a quotient chart the same rule gives an equivariant section
on the full reduced inverse image of $C$, agreeing generically
on every branch with the pullback from $Y_{\reg}$.

Choose $q$ so that the $q$th power of the bundle descends.
In a descended frame the $q$th power of the section has invariant
coefficient. Average a local extension of that coefficient over
the group to descend it to $C$. On the normalization the induced
section is nonzero, so $q(K_{\F}+C)\cdot C\ge0$.

For a surface of Fano type write $\Delta=dC+\Delta'$ with $C$
absent from $\Delta'$. Since $d<1$ and $\Delta'\cdot C\ge0$,
\begin{equation}\label{e:tan}
 N\cdot C\ge-(K_Y+C)\cdot C
    =A\cdot C+\Delta'\cdot C+(d-1)C^2>0\qquad(C^2\le0).
\end{equation}
\end{proof}

\par\Needspace{7\baselineskip}
\begin{lem}\label{l:run}
Let $Y$ be of Fano type and $\mathcal A\subset Y_{\reg}$ compact.
There is a birational contraction, isomorphic near $\mathcal A$, to a
surface of Fano type on which every negative curve meets the
image of $\mathcal A$.
\end{lem}
\begin{proof}
By the cone and contraction theorems~\cite[Theorem~3.7]{KM},
$\NE(Y)$ is rational polyhedral with contractible extremal rays.
For $E^2<0$, express $[E]$ as a nonnegative combination of classes
of irreducible ray generators. One must intersect $E$ negatively,
so it is $E$ itself. No other curve has class on this ray.

If $E$ misses $\mathcal A$, contract it by $\pi:Y\to Y'$ and put
$\Delta'=\pi_*\Delta$. The target is $\mathbb Q$-factorial
\cite[Proposition~3.36]{KM}. We have
\begin{equation}\label{e:contraction}
 K_Y+\Delta=\pi^*(K_{Y'}+\Delta')+cE,\qquad
 c=\frac{(K_Y+\Delta)\cdot E}{E^2}>0 .
\end{equation}
On a common resolution the discrepancies increase by the
coefficients of the total transform of $cE$, so $(Y',\Delta')$
is klt. The pullback $A+cE$ of $-(K_{Y'}+\Delta')$ is positive
on each noncontracted curve and has square $A^2+cA\cdot E>0$.
By Nakai--Moishezon, $Y'$ is of Fano type. Each contraction is
an isomorphism near $\mathcal A$ and lowers the Picard number,
so after finitely many steps every negative curve meets the
image of $\mathcal A$.
\end{proof}

\begin{lem}\label{l:positive}
Suppose $\F$ has a compact minimal set $\mathcal A$ without compact
leaves in $Y_{\reg}\setminus\sing\F$, where $Y$ is of Fano type.
If every negative curve meets $\mathcal A$ and $\rho(Y)>1$, then $N$ is ample.
\end{lem}
\begin{proof}
An invariant curve meeting $\mathcal A$ would contain a leaf
of $\mathcal A$, compact by Lemma~\ref{l:in-curve}. Thus every
negative curve is noninvariant, and~\eqref{e:tan} gives positivity
of $N$ on every birational extremal ray.

Since $\rho(Y)>1$, each remaining contraction is a fibration
to a curve. If its general fiber were invariant, the differential
would annihilate the foliation identically. Every leaf in
$\mathcal A$ would then lie in a fiber, again contradicting
Lemma~\ref{l:in-curve}.

The general fiber has square zero, so~\eqref{e:tan} again gives
positivity. Kleiman's criterion makes $N$ ample.
\end{proof}

\begin{lem}\label{l:picard}
If a foliation $\F$ on a surface $Y$ of Fano type has a compact minimal
set $\mathcal A$ without compact leaves in $Y_{\reg}\setminus\sing\F$,
then $N\not\equiv0$.
\end{lem}
\begin{proof}
Suppose $N\equiv0$. A Cartier multiple pulls back to a numerically trivial line bundle
on a projective resolution, hence has zero real Chern class by
the Hodge index theorem. The $\partial\db$-lemma gives a flat
metric whose root defines a flat length $h_0$ on $N$ near $\mathcal A$.

Take a multiple of $-K_Y=A+\Delta$ for which both summands are
Cartier. The proof of Lemma~\ref{l:big} applies on $Y_{\reg}$,
since the separating measure is supported on $\mathcal A$.
Holomorphic flow boxes satisfy~\eqref{e:motion}, so
Lemma~\ref{l:hyperbolic} gives a normal length $h_+$ of positive
plaque curvature. Thus
\[
 \sqrt{-1}\,\partial\db\log(h_0^2/h_+^2)
                =-\sqrt{-1}\,\partial\db\log h_+^2>0
\]
on plaques, contradicting the maximum principle for
$h_0/h_+$ on $\mathcal A$.
\end{proof}

\par\Needspace{6\baselineskip}
\begin{proof}[Proof of Theorem~\ref{t:klt}]
Suppose a holomorphic foliation $\F$ on $Y$ has a compact minimal
set $\mathcal A\subset Y_{\reg}\setminus\sing\F$ without compact leaves.
Apply Lemma~\ref{l:run} and saturate the pushforward foliation on
the resulting surface $Y_*$. The contraction is an isomorphism
near $\mathcal A$, so its image $\mathcal A_*$ is still a regular
minimal set.

For the normal class $N_*$ of the saturated foliation on $Y_*$,
we obtain
\begin{equation}\label{e:after-contraction}
                          N_*^2\le0
\end{equation}
by Theorem~\ref{t:sign} if $\mathcal A_*\ne Y_*$ and by~\eqref{e:adapted}
otherwise.

If $\rho(Y_*)>1$, Lemma~\ref{l:positive} makes $N_*$ ample.
If $\rho(Y_*)=1$, Lemma~\ref{l:picard} makes $N_*$ a nonzero
numerical multiple of an ample class. Either way $N_*^2>0$,
contrary to~\eqref{e:after-contraction}. Thus $\mathcal A$
contains a compact leaf and equals it by minimality.
\end{proof}

\subsection{Compact leaves and fibrations}

\begin{lem}\label{l:free}
Let $V_0$ be a smooth projective $n$-fold, $n\ge2$, with
$H^1(V_0,\OO_{V_0})=0$. A smooth connected divisor $D$ with trivial
normal bundle is a reduced fiber of a unique fibration $V_0\to\PP^1$
up to a base automorphism. Two disjoint such divisors give the
same fibration.
\end{lem}
\begin{proof}
Since $\OO_D(D)$ is trivial, we have
\begin{equation}\label{e:pencil-sequence}
 0\longrightarrow\OO_{V_0}\longrightarrow\OO_{V_0}(D)
                   \longrightarrow\OO_D\longrightarrow0 .
\end{equation}
The vanishing of $H^1(V_0,\OO_{V_0})$ gives a lift of $1$.
Together with the section defining $D$ it spans the base point
free pencil $|D|$.

In the Stein factorization, the finite map has a single point
over the value defining $D$, with ramification index one, since
$D$ is connected and reduced. Thus the pencil has connected fibers.

Any fibration with fiber $D$ has base $\PP^1$ by $H^1(V_0,\OO_{V_0})=0$
and uses this pencil. If disjoint $D,D'$ define $f,f'$, the compact
image $f'(D)$ omits $f'(D')$ and is therefore a point.
For any ample $H$,
\begin{equation}\label{e:twofibers}
                  D\cdot(f')^*\OO(1)\cdot H^{n-2}=0 .
\end{equation}
Thus $f'$ is constant on a general fiber of $f$ and factors through
$f$. Connectedness of its fibers makes the base map an automorphism.
\end{proof}

\begin{lem}\label{l:circle}
Let $f:V_0\to\Sigma$ be a fibration from a smooth projective variety.
A connected closed $C^1$ hypersurface $M$ which is a union of
smooth reduced fibers is $f^{-1}(\Gamma)$ for an embedded circle
$\Gamma$ of regular values. The circle has the regularity of $M$.
Conversely, every such inverse image is connected and Levi-flat.
\end{lem}
\begin{proof}
Put $\Gamma=f(M)$. Since $M=f^{-1}(\Gamma)$ and $\ker df\subset TM$,
a local holomorphic section $\sigma$ is transverse to $M$.
Thus $\Gamma=\sigma^{-1}(M)$ locally has the regularity of $M$
and is a circle by compactness and connectedness.

Conversely, the inverse image of such a circle is foliated by
the complex fibers and is connected by properness of $f$ and
connectedness of the fibers.
\end{proof}

On the smooth surface $S$ of Theorem~\ref{t:lam},
Kawamata--Viehweg vanishing for $(S,\Delta)$ \cite[Chapter~2]{KM}
and Hodge decomposition give
\begin{equation}\label{e:fano-vanishing}
     H^i(S,\OO_S)=0\quad(i>0),\qquad H^1(S,\R)=0 .
\end{equation}

\begin{lem}\label{l:compact}
An accumulated compact leaf of a lamination satisfying
\eqref{e:motion}, or a compact regular leaf of a holomorphic
foliation, is a fiber of a rational curve fibration. It has a
neighborhood of compact leaves.
\end{lem}
\begin{proof}
For such a leaf $C$, Corollary~\ref{r:nonisolated} gives $C^2=0$,
so $\Delta\cdot C\ge0$ even if $C$ is a component of $\Delta$.
Adjunction gives
\begin{equation}\label{e:adj-fano}
       2-2g(C)=-K_S\cdot C=A\cdot C+\Delta\cdot C>0 .
\end{equation}
Hence $C\simeq\PP^1$ and its degree-zero normal line is trivial.
By~\eqref{e:fano-vanishing} and Lemma~\ref{l:free}, $C$ is a
smooth fiber of a fibration whose general fiber is rational by
adjunction. Reeb stability \cite[Theorem~5.3]{Candel} gives the
neighborhood of compact leaves.
\end{proof}

\par\Needspace{5\baselineskip}
\begin{proof}[Proof of Theorem~\ref{t:lam}]
Lemma~\ref{l:carried} gives~\eqref{e:motion}. For a leaf $L$ take
a minimal set $\mathcal A\subset\overline L$ by Lemma~\ref{l:minimal}.
If $\mathcal A$ had no compact leaf, bigness of $-K_S$ and
\eqref{e:fano-vanishing} would give a global holomorphic foliation
regular along $\mathcal A$ by Corollary~\ref{c:big}, contradicting
Theorem~\ref{t:klt}.

Thus $\mathcal A$ is a compact leaf. If isolated, it equals $L$.
Otherwise $L$ meets the neighborhood of compact leaves given
by Lemma~\ref{l:compact}. In either case $L$ is compact.

Now suppose no plaque is isolated. By Lemma~\ref{l:compact}
each leaf is a smooth reduced fiber of a rational curve
fibration. Disjointness and Lemma~\ref{l:free} give a common
fibration $f$. Thus $\mathcal K=f^{-1}(B)$, where $B=f(\mathcal K)$
is a compact set of regular values.
\end{proof}

\par\Needspace{5\baselineskip}
\begin{proof}[Proof of Corollary~\ref{t:main}]
Let $M\subset S$ be a connected closed $C^{1,1}$ Levi-flat
hypersurface. Its transversals are intervals, so
Theorem~\ref{t:lam} gives $M=f^{-1}(B)$. Lemma~\ref{l:circle}
identifies $B$ as an embedded $C^{1,1}$ circle of regular values
and proves the converse.

The fibers in $M$ are its Levi leaves since their tangent lines
are the complex tangent lines of $M$. By Lemma~\ref{l:free}
one such leaf determines $f$ up to a base automorphism.
\end{proof}

Let $M\subset S$ be a connected closed real hypersurface foliated
by complex curves. Suppose that
\[
                       M\in\bigcap_{0<\alpha<1}C^{1,\alpha}.
\]
Thus $M$ belongs to all these classes simultaneously, with
H\"older constants that may depend on $\alpha$. Then $M=f^{-1}(\Gamma)$
for a rational curve fibration $f$ as in Corollary~\ref{t:main}.
The embedded circle $\Gamma$ consists of regular values and has
the same regularity as $M$. Indeed, Lemma~\ref{l:carried}
gives~\eqref{e:motion} with one coefficient $u$ for all $\alpha$.
The proof of Theorem~\ref{t:lam} now applies, and
Lemma~\ref{l:circle} gives the asserted regularity of $\Gamma$.

Each hypersurface in Corollary~\ref{t:main} is $C^1$ diffeomorphic
to $S^2\times S^1$, since its orientation-preserving monodromy is
isotopic to the identity by Smale's theorem~\cite{Smale}.

The complement is a union of compact fibers. For Levi-flats
with $1$-convex complement, see Adachi and
Biard~\cite[Theorem~1]{ABi} on transversely affine foliations.

\begin{cor}\label{t:global}
For a holomorphic foliation $\F$ by curves on $S$, every noncompact
regular leaf accumulates at $\sing\F$. A compact regular leaf forces
$\F$ to be induced by a rational curve fibration.
\end{cor}
\begin{proof}
A leaf closure disjoint from $\sing\F$ is a compact lamination.
Its holomorphic flow boxes satisfy~\eqref{e:motion}, so the proof
of Theorem~\ref{t:lam} gives compactness of the leaf.

Given a compact regular leaf, Lemma~\ref{l:compact} gives an open
neighborhood of compact leaves. By Lemma~\ref{l:free} they form part of
one pencil. The saturated foliations agree there, hence on $S$.
\end{proof}

For nontrivial minimal sets in $\PP^2$, Camacho, Lins Neto and
Sad~\cite[Theorem~1]{CLS} proved uniqueness if one exists, and
Bonatti, Langevin and Moussu~\cite{BLM} found a leaf with
hyperbolic holonomy. By Cerveau~\cite[\S3]{Ce}, either the set is
Levi-flat or the holonomy group of that leaf is abelian and
linearizable.

\begin{cor}\label{r:plane}
Every regular leaf of a holomorphic foliation on $\PP^2$
accumulates at a singularity.
\end{cor}
\begin{proof}
By Corollary~\ref{t:global}, a leaf closure avoiding the
singularities would give a fibration of $\PP^2$. Its distinct
fibers would contradict B\'ezout's theorem.
\end{proof}

Ivashkovich~\cite[Theorem~1 and Corollary~3]{Iv} stated this
accumulation result and the nonexistence of closed real analytic
Levi-flat hypersurfaces in $\PP^2$. Our proofs are independent of
these assertions. The relation to the research draft
in~\cite{AdData} is described in the introduction.

\subsection{The possible fiber classes}

\begin{prop}\label{p:finite}
The fibrations in Corollary~\ref{t:main}, up to base automorphisms,
correspond bijectively to the integral nef numerical classes $F$
with
\begin{equation}\label{e:pencil}
                           F^2=0,\qquad -K_S\cdot F=2 .
\end{equation}
There are finitely many such classes, and every class occurs.
\end{prop}
\begin{proof}
A general rational fiber is nef, has square zero and satisfies
$-K_S\cdot F=2$ by adjunction.
Conversely, choose a Cartier representative of $F$. Since
$F-(K_S+\Delta)=F+A$ is ample, the base point free theorem
\cite[Theorem~3.3]{KM} gives a free multiple of $F$.
Its image is a curve because $F\not\equiv0$ and $F^2=0$.
After Stein factorization the base is $\PP^1$ by
\eqref{e:fano-vanishing}.

A general fiber $C$ is numerically proportional to $F$. Since
$-K_S\cdot C>0$, adjunction gives $C\simeq\PP^1$ and
$-K_S\cdot C=2$, so $C\equiv F$. Two pencils with this class
agree up to a base automorphism by~\eqref{e:twofibers}.

By the Hodge index theorem $A\cdot F>0$ on the nef cone away
from zero. Thus $A\cdot F=2-\Delta\cdot F\le2$ confines the
classes in~\eqref{e:pencil} to a compact subset of the nef cone,
which contains only finitely many lattice points. A small
circle of regular values realizes each pencil by Lemma~\ref{l:circle}.
\end{proof}

Ivashkovich~\cite[Corollaries~4 and~7]{Iv} stated the real analytic
classification on the Hirzebruch surfaces. On $\PP^1\times\PP^1$,
P\'erez-Garrand\'es~\cite[Corollary~4.1]{PG} ruled out closed
laminar currents of mass one for Lipschitz laminations with a unique
minimal set and no compact leaves.

\begin{ex}\label{x:ruling}
On the Hirzebruch surface $\mathbb F_e$ let $C_0$ be a section
of square $-e$ and $P$ a ruling fiber. For rational $d<1$ close to
one, $-(K_{\mathbb F_e}+dC_0)=(2-d)C_0+(e+2)P$ is ample.
For a nef class $F=aC_0+bP$,
\[
                  a\ge0,\quad b\ge ea,\quad F^2=a(2b-ea).
\]
For $e>0$ the only isotropic nef ray is generated by $P$.
Thus every connected closed $C^{1,1}$ Levi-flat hypersurface is
a union of ruling fibers. For $e=0$ the two rulings give precisely
the products of $\PP^1$ with a circle in either factor.
\end{ex}

\begin{ex}\label{x:count}
On the blowup of the plane at $r$ points in del Pezzo position,
the numbers of pencils up to base automorphisms are
\[
 \begin{array}{c|rrrrrrrr}
 r&1&2&3&4&5&6&7&8\\ \hline
 \text{pencils}&1&2&3&5&10&27&126&2160 .
 \end{array}
\]
For $3\le r\le8$ the table gives the conic bundle counts of Castravet
and Pirio~\cite[Table~1]{CP}. For $r=1,2$, write $F=aH-\sum_i m_iE_i$
in the line and exceptional classes. By nefness and~\eqref{e:pencil},
\[
       (3a-2)^2=\Big(\sum_i m_i\Big)^2
                      \le r\sum_i m_i^2=ra^2,\qquad a\ge1 .
\]
Thus $a=1$ and the pencils are $|H-E_i|$.
\end{ex}

\begin{ex}\label{x:outside}
Without the Fano type hypothesis, compact leaves need not be
rational. For an elliptic curve $E$ and a smooth circle
$B\subset\PP^1$, the Levi-flat $B\times E\subset\PP^1\times E$
has elliptic leaves.

There need not be any compact leaf. Put
$E_a=\CC/(a\Z+\sqrt{-1}\,\Z)$ for $a>0$. On $E_1\times E_{\sqrt2}$
the equation $\operatorname{Im}(w-z)=0\bmod\Z$ defines a closed
Levi-flat hypersurface. Each leaf is the image of a line
$w-z=c$ with $c\in\R$ and is dense in this hypersurface, since
real lattice translations shift $c$ by the dense subgroup $\Z+\sqrt2\,\Z$.
\end{ex}

\begin{ex}\label{x:branched}
We modify Example~\ref{x:outside} to obtain a foliation with
trivial normal bundle, four isolated singularities and a compact
minimal set without compact leaves. Put $a_1=1$, $a_2=\sqrt2$.
For $i=1,2$ take a connected double cover $f_i:C_i\to E_{a_i}$
branched at two distinct points $P_i,Q_i$. To construct it, choose
a line bundle $L_i$ of degree one with
$L_i^{\otimes2}\simeq\OO(P_i+Q_i)$. Such a choice is possible
since multiplication by two on $\operatorname{Pic}^0(E_{a_i})$
is surjective. Taking the square root of a section with divisor
$P_i+Q_i$ gives the cover. The simple branch points make it
smooth, and ramification rules out a disjoint union of two
degree-one covers.

Let $X=C_1\times C_2$ and $F=f_1\times f_2$. Write $z,w$ for
the coordinates on the covering planes of the two elliptic
curves. The closed holomorphic form
\[
                       \omega=F^*(dw-dz)
\]
vanishes precisely at the four pairs of ramification points.
It has no divisorial zero, so the foliation it defines has
trivial normal bundle. The imaginary parts of both period
lattices equal $\Z$. Thus
\[
 H\colon X\longrightarrow\R/\Z,\qquad
 H(x)=\operatorname{Im}(w-z)\bmod\Z,
\]
where $(z,w)$ is any lift of $F(x)$, is well defined and
surjective. Since $dH=\operatorname{Im}\omega$,
each regular level is a nonempty compact saturated set disjoint
from the singularities. It therefore contains a compact minimal set.

On a compact regular leaf the restrictions of $F^*dz$ and
$F^*dw$ would coincide. Every period of their common restriction
would lie in
\[
 (\Z+\sqrt{-1}\,\Z)\cap(\sqrt2\,\Z+\sqrt{-1}\,\Z)=\sqrt{-1}\,\Z .
\]
Its real part would have a single-valued harmonic primitive,
constant by compactness. The common holomorphic differential
would vanish. Thus $F$ would map a curve to a point, contrary
to finiteness. In particular, the singularity hypothesis in
Corollary~\ref{c:integrating-factor} cannot be omitted even when
the normal bundle is trivial.
\end{ex}

\section{Very ample surface sections}\label{sec:higher}

For $n\ge3$, let $V,H_1,\ldots,H_{n-2}$ be as in
Theorem~\ref{t:high}. Let $\mathcal H\subset V$ be a nonempty
compact lamination by complex hypersurfaces locally contained in
$C^{1,1}$ real hypersurfaces.

\subsection{From a curve to a compact leaf}

\begin{lem}\label{l:slices}
A dense set of tuples in $\mathcal P=\prod_{i=1}^{n-2}|H_i|$
defines smooth surfaces of Fano type transverse to all plaques
they meet. Such a surface can be chosen to meet any prescribed
open plaque disc.
\end{lem}
\begin{proof}
Put $r=n-2$ and $d=\dim_\CC\mathcal P$. A tuple with local
equations $s_i$ fails transversality at $x\in \mathcal H$ precisely when
\begin{equation}\label{e:incidence}
 s_i(x)=0\quad(1\le i\le r),\qquad
       \rank\big(ds_i(x)|_{\cT_x}\big)_{i=1}^r<r .
\end{equation}
Very ampleness gives arbitrary first jets at $x$. On the affine
cones the values impose $r$ independent conditions, and the
$r\times(r+1)$ matrix of restricted derivatives satisfies
\[
 \operatorname{codim}_{\CC}\{\rank=k\}=(r-k)(r+1-k)\ge2\qquad(k<r).
\]
These codimensions are unchanged by projectivization.

The containing hypersurface extends $\cT$ to a Lipschitz field
of complex tangent planes. Use local Lipschitz frames and smooth
right inverses to first-jet evaluation. Parametrizing each rank
stratum with the normal derivatives and kernel coordinates free
gives countably many Lipschitz charts of real dimension at most
\[
                (2n-1)+2(d-r-2)=2d-1.
\]
The projections have measure zero. Thus a dense set of smooth
sections of Fano type is transverse to all plaques it meets.

To meet a prescribed plaque disc, impose zero values and independent
restricted differentials at one point of the disc. The intersection
persists under small perturbations.
\end{proof}

\begin{lem}\label{l:algebraize}
Let $L$ be a leaf of a compact lamination by complex hypersurfaces
in a smooth projective $n$-fold $V_1$, $n\ge3$. If $L$ contains a
smooth connected compact curve $C$ with $N_{C/L}$ ample, then
$L$ is a smooth compact algebraic divisor.
\end{lem}
\begin{proof}
By Chow's theorem $C$ is algebraic. The injective immersion
of $L$ embeds a relatively compact neighborhood of $C$ in $V_1$
by compactness of its closure.

Let $J$ be the ideal of $C$ in $V_1$ and $I$ the analytic
ideal of the embedded germ of $L$ along $C$. Write $C_k$ for
the subscheme defined by $J^{k+1}$. On $C_k^{\rm an}$ the ideal
cut out by $L$ is
\[
                I_k=(I+J^{k+1})/J^{k+1},
\]
where $J$ also denotes its analytification. The image of $I_{k+1}$
under $\OO_{C_{k+1}^{\rm an}}\to\OO_{C_k^{\rm an}}$ is exactly $I_k$.
Since each $C_k$ is projective, GAGA algebraizes $I_k$.
Viewing $I_k$ as a sheaf on $C_{k+1}^{\rm an}$ by the closed
immersion, we obtain the same equality of images algebraically
by exactness and faithfulness of analytification.
The ideals therefore define a formal subscheme
$\widehat L_C\subset\widehat{(V_1)}_C$. It is smooth along $C$
since its completed local rings there are those of the smooth
leaf germ. Its normal bundle along $C$ is $N_{C/\widehat L_C}
\simeq N_{C/L}$, which is ample.

By Bost~\cite[Theorem~3.5]{Bost} the Zariski closure of this formal
germ is a divisor $D$. Its local equations restrict to functions
on $L$ vanishing to every order along $C$. Their convergent Taylor
series vanish near $C$, so analytic continuation gives $L\subset D$.

Lemma~\ref{l:in-curve} makes $L$ compact, hence embedded.
Chow's theorem gives algebraicity.
\end{proof}

\begin{lem}\label{l:lefschetz}
Let $D$ be a smooth connected projective variety of dimension $n-1$.
A transverse intersection $C$ of $n-2$ very ample divisors on $D$
is connected, and $\pi_1(C)\to\pi_1(D)$ is surjective.
\end{lem}
\begin{proof}
For smooth successive sections use the Lefschetz hyperplane
theorem~\cite[\S3.1.B]{Laz}. Otherwise perturb the tuple slightly
to obtain such sections by Bertini.

Transversality makes the final intersections a proper submersion
over the perturbation interval. By Ehresmann's theorem the
inclusions in $D$ are homotopic after trivialization, so both
assertions persist.
\end{proof}

\begin{lem}\label{l:highcompact}
Every leaf of $\mathcal H$ is a smooth compact algebraic divisor.
\end{lem}
\begin{proof}
For a leaf $L$, choose a transverse section $S_H$ meeting $L$ by
Lemma~\ref{l:slices}. By the implicit function theorem with parameters,
$\mathcal H\cap S_H$ is a compact lamination by curves.
The containing hypersurfaces also meet $S_H$ transversely.

A leaf $C$ of this lamination through a point of $L\cap S_H$
lies in $L$ and is compact by Theorem~\ref{t:lam}. Transversality gives
\begin{equation}\label{e:slice-normal}
                N_{C/L}=\bigoplus_{i=1}^{n-2}\OO_C(H_i).
\end{equation}
Each summand has positive degree. Lemma~\ref{l:algebraize}
therefore makes $L$ a smooth compact algebraic divisor.
\end{proof}

\begin{prop}\label{p:highleaves}
If no plaque of $\mathcal H$ is isolated, its leaves are simply connected
smooth reduced fibers of one fibration $V\to\PP^1$.
\end{prop}
\begin{proof}
Let $D$ be a leaf, compact by Lemma~\ref{l:highcompact}. Choose
a transverse section $S_H$ meeting $D$ by Lemma~\ref{l:slices}.
By transversality, nearby plaques meet $S_H$ in distinct graphs
converging to the central graph on a common disc. Thus the
intersection lamination has no isolated plaques and its leaves
are rational by Theorem~\ref{t:lam}.

For a leaf $C\subset D\cap S_H$,
Lemma~\ref{l:lefschetz} gives
\[
                       D\cap S_H=C,\qquad \pi_1(D)=0 .
\]
By Lemma~\ref{l:carried} and Corollary~\ref{r:nonisolated},
$N_{D/V}$ is flat, hence trivial. Weak Lefschetz and
\eqref{e:fano-vanishing} give $H^1(V,\R)=H^1(S_H,\R)=0$,
so $H^1(V,\OO_V)=0$. Lemma~\ref{l:free} gives a fibration with
fiber $D$, the same for all leaves by disjointness.
\end{proof}

\par\Needspace{14\baselineskip}
\begin{proof}[Proof of Theorem~\ref{t:high}]
For $n=2$ the classification follows from Corollary~\ref{t:main}.
For $n\ge3$ a Levi-flat hypersurface has interval transversals.
Proposition~\ref{p:highleaves} identifies its leaves as smooth
reduced fibers of one fibration, and Lemma~\ref{l:circle} gives
the required $C^{1,1}$ circle.

Suppose $\rho(V)=1$. Every nonzero effective divisor is numerically
a positive multiple of an ample class $H$. Any two such divisors
$D,D'$ meet since $D\cdot D'\cdot H^{n-2}>0$. This rules out a
fibration and hence the hypersurface.

Every leaf of a lamination as in the theorem is compact by
Theorem~\ref{t:lam} for $n=2$ and Lemma~\ref{l:highcompact}
for $n\ge3$. The leaves are therefore smooth algebraic divisors
by Chow's theorem. Since distinct leaves are disjoint, there
can be only one.
\end{proof}

\subsection{Finiteness and the degree of a fiber}

For $n\ge3$, restriction to a general surface section determines
the numerical class of a fiber on $V$.

\begin{prop}\label{p:highfinite}
There are only finitely many fibrations $V\to\PP^1$ up to base
automorphisms.
\end{prop}
\begin{proof}
Fix a general surface section $S_H$ of Fano type. Each fibration
$f:V\to\PP^1$ restricts nontrivially to $S_H$, since a general fiber
$D$ satisfies $D\cdot H_1\cdots H_{n-2}\cdot A>0$ for an ample $A$.

For each $f$, take $D$ over a common regular value of $f$ and
$f|_{S_H}$. Then $D\cap S_H$ is connected by Lemma~\ref{l:lefschetz}
and rational by~\eqref{e:adj-fano}. Stein factorization gives
connectedness of every fiber of $f|_{S_H}$. By Proposition~\ref{p:finite}
there are finitely many restricted fiber classes.

By weak Lefschetz, $H^2(V,\R)\to H^2(S_H,\R)$ is injective.
A numerically trivial divisor on $S_H$ has zero real Chern
class by the Hodge index theorem. Thus $N^1(V)_\R\to N^1(S_H)_\R$
is injective. Only finitely many fiber classes occur on $V$,
each determining the fibration up to a base automorphism
by~\eqref{e:twofibers}.
\end{proof}

\begin{prop}\label{p:mindegree}
If $H_i=H$ for all $i$, every smooth fiber $D$ of a fibration $V\to\PP^1$
has minimal degree in the embedding by the complete linear system
of $\OO_D(H)$.
\end{prop}
\begin{proof}
Cut $D$ by $n-2$ general members of $|H|$. The resulting smooth
connected curve $C$ is a fiber on a surface section of Fano type.
It has square zero and is rational by~\eqref{e:adj-fano}.
Lefschetz and Hodge theory give $H^1(U,\OO_U)=0$ for $U=D$
and for each intermediate section $U$.

For each successive cut $U'\subset U$ the sequence
\[
 0\longrightarrow\OO_U\longrightarrow\OO_U(H)
                \longrightarrow\OO_{U'}(H)\longrightarrow0
\]
shows that the dimension of the space of sections drops by one.
Writing $e=H^{n-1}\cdot D$ gives
\begin{equation}\label{e:degree-fiber}
 h^0(D,\OO_D(H))=h^0(C,\OO_C(H))+n-2=e+n-1 .
\end{equation}
The complete embedding has codimension $e-1$ and degree $e$.
\end{proof}

\begin{ex}\label{x:product}
On $V=\PP^1\times\PP^{n-1}$ take $H_i=\OO(1,1)$. The $n-2$
equations give an $(n-2)\times n$ matrix of linear forms on $\PP^1$.
Rank drop at a fixed point has codimension three, so a general
matrix has full rank everywhere. The surface section is the
projectivization of its rank two kernel, hence a Hirzebruch surface.

A fiber class of square zero restricts trivially to $\PP^{n-1}$
since $n\ge3$. Thus the fibration in Theorem~\ref{t:high} is the
first projection up to a base automorphism, and the hypersurfaces
are precisely $B\times\PP^{n-1}$ for embedded $C^{1,1}$ circles $B$.
\end{ex}

\subsection{Leaf closures of holomorphic foliations}

On compact complex manifolds of dimension at least three,
Adachi and Brinkschulte~\cite[Main Theorem]{AB} proved that every
leaf of a codimension-one holomorphic foliation with ample normal
bundle accumulates at a singularity. See also Adachi, Biard and
Brinkschulte~\cite[Theorem~5.1]{ABB}. On $V$ the surface sections
allow us to treat noncompact leaves without assuming ampleness.

\begin{lem}\label{l:holsections}
Let $\F$ be a regular holomorphic foliation of codimension one on
an open set $U\subset V$. For a compact set $K\subset U$ with empty
interior, a dense set of tuples in $\mathcal P$ gives smooth surfaces
$S_H$ of Fano type transverse to $\F$ along $K\cap S_H$.
Such a surface can be chosen to meet any prescribed open plaque disc.
\end{lem}
\begin{proof}
Use~\eqref{e:incidence} over $U$ with $\cT=T\F$. The jet coordinates
of Lemma~\ref{l:slices} make each rank stratum submersive over $U$.
For a stratum $I$ and its fiber $I_x$ over $x$, we obtain
\[
 \dim I_x\le\dim\mathcal P-(n-2)-2,\qquad
 \dim I\le n+\dim I_x\le\dim\mathcal P .
\]
Exhaust the critical locus of $I\to\mathcal P$ by compact sets.
By Sard's theorem their images have measure zero and are nowhere
dense. If $\dim I<\dim\mathcal P$, every point is critical.

In equal dimensions the projection is a local diffeomorphism
at regular points. The part of $I$ over $K$ is nowhere dense
since $I\to U$ is open. A countable cover of the regular locus
by these coordinate neighborhoods gives a meager image for
the part over $K$.

Baire's theorem gives the asserted density. As in
Lemma~\ref{l:slices}, meeting a prescribed plaque disc
transversely is a nonempty open condition.
\end{proof}

\begin{prop}\label{p:holleaves}
Suppose $K$ in Lemma~\ref{l:holsections} is nonempty and saturated.
Every leaf in $K$ is compact and simply connected. If $\F$ extends
to a possibly singular holomorphic foliation on $V$, that foliation
is induced by a fibration $V\to\PP^1$.
\end{prop}
\begin{proof}
For $L\subset K$ choose a transverse $S_H$ meeting $L$.
Local first integrals restrict to submersions near $K\cap S_H$,
so the induced lamination satisfies~\eqref{e:motion}.
As in the proof of Theorem~\ref{t:lam}, the leaf $C$ through
a point of $L\cap S_H$ is compact. Even if isolated in $K\cap S_H$,
it is a regular leaf of the restricted foliation near $C$, hence
rational by Lemma~\ref{l:compact}.

By~\eqref{e:slice-normal} and Lemma~\ref{l:algebraize}, $L$ is compact.
Lemma~\ref{l:lefschetz} gives $L\cap S_H=C$ and $\pi_1(L)=0$.
Thus the normal line is trivial by Corollary~\ref{r:nonisolated}.
As in Proposition~\ref{p:highleaves}, Lemma~\ref{l:free} gives a
fibration $f:V\to\PP^1$ with fiber $L$.

By Reeb stability nearby leaves are compact. On each of them
$f$ is constant, since the image of any leaf distinct from $L$
omits $f(L)$. The foliations agree near $L$, hence on $V$ if
$\F$ extends there.
\end{proof}

\begin{lem}\label{l:regcurve}
Every regular holomorphic foliation $\F$ of codimension one on $V$
has a compact leaf.
\end{lem}
\begin{proof}
For a general $S_H$, the incidence count in
Lemma~\ref{l:holsections} with $U=V$ gives only finitely many
tangencies, by Sard's theorem and compactness. Put
$B=N_{\F}|_{S_H}$, where $N_{\F}$ is the normal line. By
\eqref{e:adapted}, $B^2=0$.

For the normalization $\nu:\PP^1\to S_H$ of a rational curve,
the defining form induces a map
\[
                     \OO_{\PP^1}(2)\longrightarrow\nu^*B .
\]
If the map vanishes, local first integrals pull back to locally
constant functions on the normalization. The transition factors
of $\nu^*B$ are then locally constant, so $\deg\nu^*B=0$.
Otherwise $\deg\nu^*B\ge2$.
The cone theorem~\cite[Theorem~3.7]{KM} now gives nefness of $B$.

If $B\equiv0$, Riemann--Roch and Kawamata--Viehweg vanishing give
$h^0(S_H,B)=\chi(\OO_{S_H})=1$. A nonzero section has no zeros
by numerical triviality. The restricted defining form would give
a nonzero holomorphic one-form, contrary to~\eqref{e:fano-vanishing}.

As in Proposition~\ref{p:finite}, a free multiple of $B$ defines
a rational curve fibration. A general fiber $C$ avoids the
tangencies. Since $B\cdot C=0$, the map $TC\to B|_C$ vanishes.
Hence $C$ lies in a leaf $L$ transverse to $S_H$ along $C$.
Now~\eqref{e:slice-normal} makes $N_{C/L}$ ample, and
Lemma~\ref{l:algebraize} makes $L$ compact.
\end{proof}

\begin{cor}\label{c:high}
Every noncompact regular leaf of a holomorphic foliation of
codimension one on $V$ accumulates at a singularity.
If $\rho(V)=1$, every regular leaf does so.
\end{cor}
\begin{proof}
Suppose the closure of a regular leaf $L$ avoids the singular
set. It contains a minimal set $K$. If $K=V$, the foliation is
regular and Lemma~\ref{l:regcurve} contradicts minimality.
Thus $K$ has empty interior by Lemma~\ref{l:minimal}.

By Proposition~\ref{p:holleaves}, $K$ contains a compact simply
connected leaf. Reeb stability gives a neighborhood of compact
leaves meeting $L$, so $L$ is compact. For $\rho(V)=1$,
Proposition~\ref{p:holleaves} would also give a fibration,
impossible by the intersection argument in Theorem~\ref{t:high}.
\end{proof}

\begin{ex}\label{x:ci}
Let $V'$ be a smooth complete intersection of dimension at least
three and multidegree $(d_i)$ with $\sum_i(d_i-1)\le2$.
By adjunction its general linear surface section is del Pezzo,
and weak Lefschetz gives $\rho(V')=1$.

Thus $V'$ admits no closed $C^{1,1}$ Levi-flat hypersurface,
and every regular leaf of a holomorphic foliation of codimension
one accumulates at a singularity. This applies in particular to
smooth cubics and smooth intersections of two quadrics.
\end{ex}

\section{Anticanonical fibrations of genus one}\label{sec:elliptic}

For $Z$ and $p$ as in Theorem~\ref{t:ell}, choose positive
integers $a_p,k_p$ such that
\begin{equation}\label{e:ell}
 p:Z\longrightarrow\PP^1,\qquad
 \OO_Z(-a_pK_Z)\simeq p^*\OO_{\PP^1}(k_p).
\end{equation}
A free multiple of $-K_Z$ has one-dimensional image, and
$H^1(Z,\OO_Z)=0$ gives base $\PP^1$ after Stein factorization.
For a general fiber $F_p$, we have $-K_Z\equiv(k_p/a_p)F_p$.
Adjunction gives $g(F_p)=1$ and excludes vertical $(-1)$-curves.
Thus $p$ is relatively minimal.

Since $K_Z$ has negative intersection with an ample divisor, all
plurigenera vanish. Castelnuovo's criterion gives rationality,
so $\chi(\OO_Z)=1$ and Noether's formula gives $e(Z)=12$.

In particular every closed real hypersurface $M\subset Z$ is
coorientable. Its mod-two Poincar\'e dual lies in $H^1(Z,\Z/2)=0$
and restricts to the first Stiefel--Whitney class of its normal line.

\subsection{Minimal sets and the fiber class}

\begin{lem}\label{l:semicurv}
Let $\mathcal A$ be a compact minimal lamination satisfying~\eqref{e:motion}
without compact leaves. Then $p(\mathcal A)=\PP^1$ and $\mathcal A$ is invariant under
a global holomorphic foliation regular along $\mathcal A$. Its normal line
has a metric of strictly positive plaque curvature on $\mathcal A$.
\end{lem}
\begin{proof}
No leaf lies in a fiber by Lemma~\ref{l:in-curve}. Thus $p(\mathcal A)$
is open by the open mapping theorem and compact, hence is $\PP^1$.

By~\eqref{e:ell}, the $a_p$th root of the pullback of a positive
metric on $\OO(k_p)$ has positive curvature off the discrete
critical set of $p$ on each plaque. A separating measure from
Lemma~\ref{l:separate} would integrate this curvature positively
by absolute continuity on plaques, contradicting~\eqref{e:separate}.

Thus $-K_Z|_{\mathcal A}$ admits a metric of positive plaque
curvature, and so does $\cN$ by Lemma~\ref{l:hyperbolic}.
If $\mathcal A=Z$, apply Lemma~\ref{l:minimal}. Otherwise
Theorem~\ref{t:analytic} gives a foliation germ, which extends
over $Z$ by Proposition~\ref{p:exhaustion} since $H^1(Z,\R)=0$.
\end{proof}

For a fiber $\sum_i m_i C_i$, the identities $F_p\cdot C_i=0$ give
\begin{equation}\label{e:fiber-matrix}
 -\Big(\sum_i m_i x_i C_i\Big)^2
    =\sum_{i<j}m_i m_j(C_i\cdot C_j)(x_i-x_j)^2 .
\end{equation}
Connectedness implies that the multiplicity vector $(m_i)$
spans the kernel of the intersection matrix.

\begin{lem}\label{l:negcurves}
Under the hypotheses of Lemma~\ref{l:semicurv}, the negative curves
missing $\mathcal A$ are vertical $(-2)$-curves. Their intersection matrix is
negative definite if the collection is nonempty.
\end{lem}
\begin{proof}
If a $(-1)$-curve $E$ misses $\mathcal A$, blow it down by $a:Z\to Z'$.
Then $a^*(-K_{Z'})=-K_Z+E$ has square one, is orthogonal to $E$
and is nonnegative on every other curve. Thus $-K_{Z'}$ is nef
and big.

Write $-K_{Z'}\sim_{\mathbb Q}A+G$ with $A$ ample and
$G$ effective. For small rational $s>0$, $(Z',sG)$ is klt and
\[
       -(K_{Z'}+sG)\sim_{\mathbb Q}(1-s)(-K_{Z'})+sA
\]
is ample. The pushforward foliation on $Z'$ would contradict
Theorem~\ref{t:klt}. Hence every $(-1)$-curve meets $\mathcal A$.

By adjunction and nefness of $-K_Z$, all other negative curves
are vertical $(-2)$-curves. In each reducible fiber the components
missing $\mathcal A$ form a proper subset since $p(\mathcal A)=\PP^1$.
Their intersection matrix is negative definite by~\eqref{e:fiber-matrix}.
Distinct fibers are disjoint.
\end{proof}

\begin{lem}\label{l:ellmodel}
Under the hypotheses of Lemma~\ref{l:semicurv} there is a birational
morphism $\pi:Z\to\bar Z$ over $\PP^1$, isomorphic near $\mathcal A$, with $\bar Z$
projective and having at most rational double points.
Every negative curve on $\bar Z$ meets $\pi(\mathcal A)$, and $-K_{\bar Z}\equiv(k_p/a_p)\bar F$
for the general fiber class $\bar F$ on $\bar Z$.
\end{lem}
\begin{proof}
Let $E_i$ be the curves in Lemma~\ref{l:negcurves}. If there are
none, take the identity. Otherwise, for an ample rational divisor
$H$ solve
\[
     D=H+\sum_i a_iE_i,\qquad D\cdot E_j=0\quad\text{for all }j.
\]
The positive definite matrix $Q=-(E_i\cdot E_j)$ has nonpositive
off-diagonal entries and $Qa=(H\cdot E_i)_i>0$. Writing
$a=a^+-a^-$, we have $(a^-)^tQa\le-(a^-)^tQa^-$, so $a^-=0$.
Thus $D$ is nef and big, positive on all other curves.

For small rational $\delta>0$ put $\Delta=\delta(D-H)$.
Then $(Z,\Delta)$ is klt and
$D-(K_Z+\Delta)=(1-\delta)D-K_Z+\delta H$ is ample.
The base point free theorem~\cite[Theorem~3.3]{KM} applied to a
Cartier multiple of $D$ and Stein factorization contract precisely
the $E_i$.

These configurations give rational double points with
$K_Z=\pi^*K_{\bar Z}$ \cite[Chapter~4]{KM}. The fibration descends since
the contracted curves are vertical, so $-K_{\bar Z}\equiv(k_p/a_p)\bar F$.
For a negative curve $C$ on $\bar Z$, write
$\pi^*C=\widetilde C+D_{\rm exc}$ with $D_{\rm exc}$ exceptional. Orthogonality gives
\[
                      \widetilde C^2=C^2+D_{\rm exc}^2\le C^2<0 .
\]
Since $\widetilde C$ was not contracted, it meets $\mathcal A$.
\end{proof}

On the model of Lemma~\ref{l:ellmodel} write $\bar p:\bar Z\to\PP^1$
for the induced fibration and $\mathcal B=\pi(\mathcal A)$.
The pushforward foliation is regular along $\mathcal B$.

\begin{lem}\label{l:face}
On any projective klt surface $Y$ with a fibration of general fiber
class $G$, the face $\NE(Y)\cap G^\perp$ is generated by $G$ and
the components of reducible fibers.
\end{lem}
\begin{proof}
For $H$ ample, the compact slice $\{v\in\NE(Y):H\cdot v=1\}$
is the convex hull of the closure of the normalized curve classes
$[C]/(H\cdot C)$, by Carath\'eodory's theorem. Thus each extreme
point is a limit of such classes.

Since $G$ is nef, an extreme point $v$ of the face in this slice
is extreme in the slice. If $v$ comes from a curve, the curve is
vertical. Otherwise take pairwise distinct curves $C_i$
with normalized classes $v_i$ tending to $v$. Then
\[
               v^2=\lim_{i\to\infty} v_i\cdot v_{i+1}\ge0 .
\]
On a resolution the Hodge index theorem makes the form on
$G^\perp$ negative semidefinite with radical $\R G$. Thus
$v\in\R_{>0}G$. The same holds for irreducible fiber supports,
leaving only the components of reducible fibers.
\end{proof}

\par\Needspace{5\baselineskip}
\begin{lem}\label{l:vertical}
The normal class $N$ of the pushforward foliation satisfies
\begin{equation}\label{e:verticaldegree}
          N\cdot C>0\quad(C^2<0),\qquad N\cdot \bar F=0 .
\end{equation}
\end{lem}
\begin{proof}
No invariant curve can meet $\mathcal B$ by Lemma~\ref{l:in-curve}.
All negative curves and all fibers meet $\mathcal B$.
Applying~\eqref{e:tangency} to a negative curve and to a general
fiber gives
\begin{equation}\label{e:fiber-tan}
 N\cdot C\ge(k_p/a_p)\bar F\cdot C-C^2>0\quad(C^2<0),\qquad N\cdot \bar F\ge0 .
\end{equation}

Suppose $N\cdot \bar F>0$. By Lemma~\ref{l:face}, $N$ is positive on
every extremal ray orthogonal to $K_{\bar Z}$. All other extremal rays
are $K_{\bar Z}$-negative and contractible \cite[Theorem~3.7]{KM}.
Since $\bar F\not\equiv0$ and $\bar F^2=0$, we have $\rho(\bar Z)\ge2$.

For a birational contraction use~\eqref{e:fiber-tan}. For a
contraction to a curve the general fiber $C$ is noninvariant,
since otherwise every leaf of $\mathcal B$ would lie in a fiber.
Thus $N\cdot C\ge-K_{\bar Z}\cdot C>0$.

The minimum of $N$ on the compact slice of Lemma~\ref{l:face}
is attained at an extreme point, hence is positive.
Kleiman's criterion gives $N^2>0$, contrary to
Theorem~\ref{t:sign} if $\mathcal B\ne\bar Z$ and
\eqref{e:adapted} otherwise. Thus $N\cdot\bar F=0$.
\end{proof}

\subsection{A flat metric along the leaves}

\begin{lem}\label{l:fibertrans}
Every fiber of $\bar p$ has irreducible support, smooth and
transverse to the foliation at its points in $\mathcal B$.
The foliation is regular and transverse along every smooth
fiber in $\bar Z_{\reg}$.
\end{lem}
\begin{proof}
Each component of a reducible fiber would have negative square
and hence positive intersection with $N$ by~\eqref{e:verticaldegree}.
Summing with multiplicities contradicts $N\cdot\bar F=0$.

Write a fiber as $\ell C$. Since $C$ meets $\mathcal B$, it is
noninvariant. The tangency section of Lemma~\ref{l:tangency}
has degree zero after descent to the normalization, since
\begin{equation}\label{e:no-tangency}
                         (K_{\bar Z}+N+C)\cdot C=0 .
\end{equation}
It is therefore nowhere zero. At each point of $C\cap\bar Z_{\reg}$
a local generator of the foliation differentiates a reduced
equation of $C$ to a nonzero value. This proves both smoothness
of $C$ and transversality there.
\end{proof}

\begin{lem}\label{l:parallel}
Over the smooth fibers in $\bar Z_{\reg}$ the fibration $\bar p$ is locally
a holomorphic product with horizontal foliation. The normal line
has a smooth metric invariant under horizontal transport.
\end{lem}
\begin{proof}
Remove the finitely many values where $\bar p$ fails to be a smooth
family in $\bar Z_{\reg}$. By Lemma~\ref{l:fibertrans} the foliation
defines a holomorphic connection on the remaining family.

Horizontally lift a coordinate vector field on the base. Compactness
of the fiber gives a common existence time. Over a smaller disc
the flow and its inverse identify whole fibers biholomorphically.

Projection along the leaves identifies $N$ with the vertical
tangent line. Give each smooth fiber its unique flat metric of
area one. Biholomorphisms preserve this metric, so the induced
normal length is independent of the base coordinate in horizontal
product charts.
\end{proof}

\begin{prop}\label{p:ellminimal}
Every compact minimal lamination on $Z$ satisfying~\eqref{e:motion}
is a compact leaf.
\end{prop}
\begin{proof}
Suppose $\mathcal A$ is minimal without compact leaves. On the
model of Lemma~\ref{l:ellmodel} we extend the metric of
Lemma~\ref{l:parallel} across the omitted fibers near $\mathcal B$.

Over an omitted value $b_0$, write the fiber as $\ell C$ and
choose a base coordinate $t$ centered at $b_0$. At $x\in\mathcal B\cap C$,
Lemma~\ref{l:fibertrans} gives transversality. A reduced equation
$z$ of $C$ and a local first integral $w$ are therefore coordinates.
After absorbing a unit into $z$, we have
\begin{equation}\label{e:multiple}
                t\circ \bar p=z^\ell,\qquad w=\mathrm{constant}
                                      \ \text{on plaques}.
\end{equation}
For $z\ne0$, horizontal transport fixes $w$ and preserves
$\partial_w$. Thus the length of $[\partial_w]$ is independent
of $z$ on the punctured disc. It extends smoothly across $z=0$
as a function of $w$ alone. The extensions agree by continuity.

Pulling back by $\pi$ gives a normal length $h_0$ of zero plaque
curvature on $\mathcal A$. For the positive metric $h_+$ of
Lemma~\ref{l:semicurv}, $\log(h_0^2/h_+^2)$ is strictly
subharmonic on plaques and attains a maximum on $\mathcal A$,
a contradiction.
\end{proof}

\par\Needspace{5\baselineskip}
\begin{proof}[Proof of Theorem~\ref{t:ell}]
Lemma~\ref{l:carried} gives~\eqref{e:motion} for $\mathcal L$.
Each leaf closure contains a minimal set by Lemma~\ref{l:minimal},
hence a compact leaf by Proposition~\ref{p:ellminimal}.

Let $C$ be a transversely accumulated compact leaf. Then
$C^2=0$ by Corollary~\ref{r:nonisolated}. Adjunction gives
\begin{equation}\label{e:genus}
                2-2g(C)=-K_Z\cdot C=(k_p/a_p)F_p\cdot C\ge0 .
\end{equation}
If $C$ is rational, its degree-zero normal line is trivial.
Lemma~\ref{l:free} gives a fibration with fiber $C$, whose
general fiber is rational by adjunction.

Otherwise $g(C)=1$, so $F_p\cdot C=0$ and $C$ is vertical.
By~\eqref{e:fiber-matrix}, a component of a reducible fiber
has negative square. Thus $C$ is the full smooth support of a
fiber of $p$.
\end{proof}

\begin{cor}\label{c:ellglobal}
Suppose $p$ is nonisotrivial. Every noncompact regular leaf of
a holomorphic foliation on $Z$ accumulates at a singularity.
A compact regular leaf forces the foliation to be induced by $p$
or by a rational curve fibration.
\end{cor}
\begin{proof}
Let $N$ be the normal line of the foliation. A compact regular
leaf $C$ has $C^2=0$ by Corollary~\ref{r:nonisolated} and hence
satisfies~\eqref{e:genus}. If $C$ is rational, Reeb stability
and Lemma~\ref{l:free} identify the foliation with a rational
pencil as in Corollary~\ref{t:global}.

Otherwise $C$ supports a fiber of $p$. Flatness of $N|_C$
gives $N\cdot F_p=0$. If the foliation were not vertical, its
tangency section on a general fiber would be nonzero of degree
$(K_Z+N+F_p)\cdot F_p=0$ by Lemma~\ref{l:tangency}. The resulting
transversality would make $j$ constant by the local product
argument of Lemma~\ref{l:parallel}. Thus $p$ induces the foliation.

A leaf closure avoiding the singularities satisfies~\eqref{e:motion}
in holomorphic flow boxes. It contains a compact leaf by
Lemma~\ref{l:minimal} and Proposition~\ref{p:ellminimal}.
In either fibration the original leaf lies in an algebraic curve,
so Lemma~\ref{l:in-curve} makes it compact.
\end{proof}

\subsection{Holonomy of a compact elliptic leaf}

For an elliptic leaf, the key distinction is whether the
transverse line varies along the leaf. Forn\ae ss and
Sibony~\cite[Example~8]{FSlam} describe compact elliptic leaves
in Levi-flats on products of elliptic curves. For holomorphic
foliations, Koike and Ogawa~\cite[Theorem~1.1]{KO} relate
nonlinearizable irrationally indifferent holonomy to the
analytic type of the neighborhood.

Let $q:\mathcal E\to\DD$ be a holomorphic family of elliptic curves.
Suppose $E=\CC/\Lambda$ is a fiber and a leaf of a $C^1$ hypersurface
$M$ with a given foliation by complex curves.

\begin{lem}\label{l:line}
In a base coordinate centered at $q(E)$, the transverse line has
the form
\begin{equation}\label{e:line}
    dq(T_zM)=e^{az}\ell,\qquad a\in\CC,\qquad
          \operatorname{Im}(a\Lambda)\subset\pi\Z ,
\end{equation}
where $z$ is a coordinate on the covering plane and $\ell$ is a
real line. If $a\ne0$, some holonomy germ is contracting.
\end{lem}
\begin{proof}
The base coordinate $w$ trivializes $N_{E/\mathcal E}$. By Barrett
and Forn\ae ss~\cite[p.~171]{BF}, the plaques admit a $C^1$
parametrization $w=\phi(z,s)$ with real $s$ and $\phi(z,0)=0$.
Differentiation at $s=0$ gives a nonvanishing holomorphic normal
field along the plaque. A change of transverse parameter rescales
this field by a nonzero real constant.

Continue the field over the covering plane. Its $w$-component
$U$ is entire and nonvanishing, with constant real multipliers
under $\Lambda$. Thus $U'/U$ descends to $E$ and is constant.
It follows that
\[
 U(z)=u_0e^{az},\qquad dq(T_zM)=U(z)\R,\qquad
 e^{a\omega}\in\R^* \quad(\omega\in\Lambda),
\]
which gives~\eqref{e:line} with $\ell=u_0\R$.

If $a\ne0$, choose $\omega\in\Lambda$ with
$\operatorname{Re}(a\omega)<0$. The return map along this
period has derivative $e^{a\omega}$ of modulus less than one.
\end{proof}

\begin{lem}\label{l:constant}
If $dq(T_zM)$ is constant along $E$, a neighborhood of $E$ in $M$
is a union of fibers.
\end{lem}
\begin{proof}
Rotate $w$ so that the constant line is $\R$. In a differentiable
trivialization near $E$, compactness and the implicit function
theorem give a single graph
\[
                    \operatorname{Im}w=\rho(x,\operatorname{Re}w),
                               \qquad x\in E .
\]
For small real $s$ choose $x_0$ maximizing $\rho(x,s)$ and put
$w_s=s+\sqrt{-1}\,\rho(x_0,s)$. If $q$ were nonconstant on the
plaque through $(x_0,w_s)$, its open image would contain points
of real part $s$ and larger imaginary part. Hence this plaque is
vertical.

Points on vertical plaques form a nonempty open subset of the
fiber over $w_s$. It is closed by continuity of plaques and
closedness of the graph. Thus the whole fiber lies in $M$, so
$\rho(x,s)=\rho(x_0,s)$ for every $x$.
\end{proof}

\subsection{Smooth supports of multiple fibers}

Return to the fibration $p:Z\to\PP^1$ of~\eqref{e:ell}.
Suppose that $p^*(b)=dE$ with $E$ smooth, and let $t$ be a local
coordinate vanishing at $b$.

\begin{lem}\label{l:cyclic}
After normalization the base change $t=w^d$ gives a smooth family
$\widetilde p:\widetilde Z\to\DD_w$ of elliptic curves near zero.
The map to $Z$ is unramified of degree $d$, and the marked period
has the form $\tau(w)=\widehat\tau(w^d)$.
\end{lem}
\begin{proof}
Absorbing a unit into a reduced local equation $\xi$ of $E$ gives
$t=\xi^d$. Normalization separates the branches $\xi=\zeta^j w$,
where $\zeta=e^{2\pi\sqrt{-1}/d}$. Each branch maps locally
isomorphically to $Z$ and submersively to the new base.
Properness gives a smooth family after shrinking, and local
differentiable triviality gives connectedness of the central fiber.

The cyclic action permutes the local branches freely. On the
central fiber the generator translates by a point of exact order
$d$, since an elliptic curve automorphism with nontrivial linear
part has a fixed point. It acts trivially on homology there and hence throughout
the marked family by local constancy. Consequently
$\tau(\zeta w)=\tau(w)$, so $\tau$ factors through $w^d$.
\end{proof}

\begin{lem}\label{l:decknormal}
For a suitable choice of origin and marking, the generator over
$w\mapsto\zeta w$ is represented modulo the periods $1,\tau(w)$ by
\begin{equation}\label{e:cyclic}
                   G(z,w)=(z+\tau(w)/d,\zeta w).
\end{equation}
\end{lem}
\begin{proof}
For $d=1$ the formula is a period translation. Otherwise the
translating point at zero has primitive coordinates modulo $d$.
Fix a nonzero lift of the first coordinate. By the Chinese remainder
theorem the second has a lift coprime to the first. The resulting
primitive vector can be taken second in an oriented integral basis.

Choose a section and normalize the first period. The action fixes
the marked cycles, so it lifts to $(z,w)\mapsto(z+\rho(w),\zeta w)$
with $\rho(0)=\tau(0)/d$. Its $d$th power translates by a period
whose integral coordinates are constant. Evaluating them at zero gives
\[
                       \sum_{j=0}^{d-1}\rho(\zeta^jw)=\tau(w).
\]

Thus $f(w)=\tau(w)/d-\rho(w)$ has no terms of degree divisible by $d$.
Dividing the other Taylor coefficients by $\zeta^j-1$, bounded
away from zero for $d\nmid j$, gives a holomorphic $B$ with
$B(\zeta w)-B(w)=f(w)$. The coordinate $z+B(w)$ gives~\eqref{e:cyclic}.
\end{proof}

When $d>1$, $dp$ vanishes on $E$. The \emph{transverse line} at
such a leaf will always mean the line for $\widetilde p$ along
the connected central fiber of the cover.

\begin{lem}\label{l:coor}
Let a cooriented $C^1$ hypersurface foliated by complex curves
contain $E$ as a leaf. If the transverse line is constant, then
$d=1$ and a neighborhood of $E$ in the hypersurface consists of
fibers of $p$.
\end{lem}
\begin{proof}
The pulled-back coorientation and the complex orientations of the
surface and plaques orient the transverse line on the cover.
A constant line has constant orientation along the connected
central fiber. Multiplication by $\zeta$ preserves this orientation,
so $\zeta=1$ and $d=1$. Now apply Lemma~\ref{l:constant}.
\end{proof}

For a connected closed $C^{1,1}$ Levi-flat hypersurface $M\subset Z$
put
\[
                     B_M=\{b:\supp p^*(b)\subset M\}.
\]
The complementary set $p(Z\setminus M)$ is open, so $B_M$ is closed.

\begin{lem}\label{l:verticalset}
The supports over $B_M$ are smooth and are precisely the vertical
leaves of $M$. At every accumulation point of $B_M$ the transverse
line on the cover is constant.
\end{lem}
\begin{proof}
A vertical leaf is compact by Lemma~\ref{l:in-curve}. Its transversal
is an interval, so its square is zero by Corollary~\ref{r:nonisolated}.
It is therefore the whole support by~\eqref{e:fiber-matrix}.
Conversely, if a support lies in $M$, a disc in its smooth locus
is tangent to the complex tangent distribution. Uniqueness of
integral plaques places the disc in a leaf, which is vertical by
analytic continuation.

For distinct $b_j\in B_M$ tending to $b$, choose roots
$w_j^{d_b}=t(b_j)$ on the cover of Lemma~\ref{l:cyclic}. Pass to
a subsequence with $w_j/|w_j|\to v$. The lifted hypersurface
contains the fibers over $w_j$. A local section through any point
of the central fiber gives secants projecting in the limiting
direction $v$. Thus the transverse line is $\R v$ everywhere.
\end{proof}

\begin{prop}\label{p:holonomy}
Suppose $M$ is not the inverse image of a circle of regular values
under $p$ or a rational curve fibration. Then $p(M)=\PP^1$.
The compact leaves are the smooth supports $E_b$, $b\in B_M$, of
a nonempty finite collection of fibers. Each has varying transverse
line on the cover and contracting holonomy.
\end{prop}
\begin{proof}
By coorientability and Lemma~\ref{l:coor}, the vertical leaves
with constant line form an open union of smooth reduced fibers.
The union is closed by Lemma~\ref{l:verticalset}, since a limit
over distinct values has constant line.

If nonempty, this union would equal $M$, giving the excluded
circle by Lemma~\ref{l:circle}. Thus every vertical leaf has
varying line. By Lemma~\ref{l:verticalset}, the compact set
$B_M$ has no accumulation points and hence is finite.

If $B_M$ were empty, each leaf closure would contain a compact
rational leaf by Theorem~\ref{t:ell}. Reeb stability would make
all leaves compact and rational. Their normal lines would have
degree zero by Corollary~\ref{r:nonisolated}, hence be trivial.
Lemmas~\ref{l:free} and~\ref{l:circle} would give the excluded fibration.

A compact rational leaf would now surject onto $\PP^1$
by~\eqref{e:genus} and meet a vertical leaf. Thus the compact
leaves are exactly the $E_b$ for $b\in B_M$. Each contracting
loop in Lemma~\ref{l:line} projects to a loop with conjugate
return germ since the cover is locally biholomorphic.

The remaining leaves project nonconstantly, so $p(M)\setminus B_M$
is nonempty and open in $\PP^1\setminus B_M$. It is also relatively
closed by compactness. Since $\PP^1\setminus B_M$ is connected,
$p(M)=\PP^1$.
\end{proof}

\par\Needspace{14\baselineskip}
\section{The period at an elliptic leaf}\label{sec:period}

\subsection{Regularity in a real parameter}

In the family $q:\mathcal E\to\DD$ of Theorem~\ref{t:period},
take $b=0$ and $E=q^{-1}(0)$. Choose a section, a base coordinate
$w$ and a marking. Integrating a relative holomorphic differential
with first period one identifies the family locally over the base
with the quotient of $\CC\times\DD$ by
\begin{equation}\label{e:deck}
 T_\omega(z,w)=(z+\omega(w),w),\qquad
                   \omega=1,\ \tau,\quad\operatorname{Im}\tau>0 .
\end{equation}
Let $\mu_M$ denote the modulus of the derivatives of order $r$
in the graph charts of a $C^r$ hypersurface $M$, as in
Theorem~\ref{t:period}. Set $\nu(h)=h+\mu_M(h)$. Subdividing
a segment gives
\begin{equation}\label{e:subdivide}
               \nu(t)\le(1+t/h)\nu(h)\qquad(t,h>0).
\end{equation}
Since lower derivatives are locally Lipschitz, the chain rule
and real inversion preserve bounds of the form $C\nu(Ch)$
under smooth changes of graph coordinates.

\begin{lem}\label{l:regularity}
Let $M$ be a $C^r$ hypersurface foliated by complex curves, $r\ge1$.
After a rotation of $w$, parametrize the plaques $w=\phi(z,s)$ by
$s=\operatorname{Re}\phi(0,s)$. On smaller boxes $\phi$ and every
plaque derivative are $C^r$ in $s$ and their derivatives of order
$r$ have modulus at most $C\nu(Ch)$. Changes of real transverse
parameter satisfy the same estimate.
\end{lem}
\begin{proof}
By Barrett and Forn\ae ss~\cite[p.~171]{BF}, the foliation is
$C^r$, including for $r=1$. Write
$\operatorname{Im}w=\rho(z,\operatorname{Re}w)$ and
$t(s)=s+\sqrt{-1}\,\rho(0,s)$. Letting the parameters
coalesce in~\eqref{e:argument} gives
\begin{equation}\label{e:graph-derivative}
 \begin{aligned}
 \phi_s(z,s)&=t'(s)\exp \Psi_0(z,s),\qquad \Psi_0(0,s)=0,\\
 \operatorname{Im}\Psi_0(z,s)
       &=\arctan \rho_v(z,\operatorname{Re} \phi(z,s))-\arctan \rho_v(0,s),
 \end{aligned}
\end{equation}
where $v$ is the real argument of $\rho$.

Differentiate the second line of~\eqref{e:graph-derivative}
$r-1$ times in $s$. The derivatives of $\phi$ on the right are
locally Lipschitz. Only the $r$th derivatives of $\rho$ require
$\mu_M$. Thus $\operatorname{Im}\Psi_0$ and $t'$ have modulus
at most $C\nu(Ch)$ at order $r-1$.

The normalized Schwarz integral gives the same bound for $\Psi_0$
on a smaller disc. The first line of~\eqref{e:graph-derivative}
transfers it to $\phi_s$, and Cauchy's formula to all its plaque
derivatives. On overlaps, the nonzero transverse derivative
allows real inversion with the same bound at order $r$.
\end{proof}

\subsection{The reciprocal slope}

Write $m=m(E)<\infty$ as in~\eqref{e:degree}, so
\begin{equation}\label{e:period-series}
                 \tau(w)=\tau_0+cw^m+O(w^{m+1}),\qquad c\ne0 .
\end{equation}
In the covering space write $g=dw/dz$ for the plaque slope.

\begin{lem}\label{l:period-jet}
Let $M$ be a $C^m$ hypersurface foliated by complex curves, with
$E$ as a leaf. Suppose the transverse line varies on $E$ and let
$a\ne0$ be its exponent in~\eqref{e:line}. Off $E$ the reciprocal
slope satisfies
\begin{equation}\label{e:reciprocal}
 D(z,w)=\frac1{g(z,w)}-\frac1{aw},\qquad
 D(z+\omega(w),w)-D(z,w)=\omega'(w)
\end{equation}
on the lifted plaques for small $|w|$, locally uniformly in $z$.
\end{lem}
\begin{proof}
Continue the lifted graphs $w=\phi(z,s)$ from $z=0$, with
$\phi(z,0)=0$. Triangulate any fixed closed disc about zero in flow
boxes. Transport agrees around each triangle. Shrinking the
transversal for the finitely many transports gives single-valued
graphs compatible on nested discs.

By Lemma~\ref{l:line},
\begin{equation}\label{e:ell-slope}
 \phi_s(z,0)=u_0e^{az},\qquad
 g(z,\phi(z,s))=\phi_z(z,s)=a \phi(z,s)+o(|s|),\qquad au_0\ne0 .
\end{equation}
Thus $|w|\asymp |s|$ and $g$ does not vanish for small $s\ne0$.
Under $T_\omega$ the slope becomes $g/(1+\omega'(w)g)$.
Taking reciprocals gives~\eqref{e:reciprocal}.
\end{proof}

\begin{lem}\label{l:period-polynomial}
Under the hypotheses of Lemma~\ref{l:period-jet} there is a unique
polynomial $P$ of degree at most $m-2$, with $P=0$ for $m=1$, such
that along the plaques
\begin{equation}\label{e:finiteD}
            D(z,w)=P(w)+O\big(|w|^{m-2}\nu(C|w|)\big).
\end{equation}
\end{lem}
\begin{proof}
Expand $\phi$ and $\phi_z$ through degree $m$ in the real
parameter $s$. Lemma~\ref{l:regularity} gives holomorphic
coefficients in $z$ and remainders $O(|s|^m\nu(C|s|))$.
Since $\phi_s(z,0)\ne0$, formally invert the Taylor polynomial
of $\phi$ and substitute into that of $\phi_z$. Along the plaques,
\begin{equation}\label{e:gperiod}
         g(z,w)=aw+\sum_{j=2}^m b_j(z)w^j+
                          O\big(|w|^m\nu(C|w|)\big).
\end{equation}
Here $\nu(h)\ge h$ absorbs the terms of degree $m+1$.

By~\eqref{e:ell-slope}, taking reciprocals in~\eqref{e:gperiod}
costs two powers of $|w|$. For $m=1$ this gives
$D=O(\nu(C|w|)/|w|)$ and $P=0$. For $m\ge2$ we obtain
\eqref{e:finiteD} with coefficients $d_0(z),\ldots,d_{m-2}(z)$.
They are unique since the error is $o(|w|^{m-2})$, and entire
by compatibility on nested discs.

Suppose all coefficients below order $k$ are constant. Subtract
those terms in~\eqref{e:reciprocal}, divide by $w^k$ and let
$s\to0$. Since $k<m-1$ and $\omega'(w)=O(w^{m-1})$,
\[
                   d_k(z+1)=d_k(z+\tau_0)=d_k(z) .
\]
Double periodicity makes each entire coefficient $d_k$ constant.
\end{proof}

\par\Needspace{13\baselineskip}
\begin{lem}\label{l:deck-remainder}
With $D,P$ as in~\eqref{e:reciprocal} and~\eqref{e:finiteD}, put
\begin{equation}\label{e:remainderQ}
            Q(z,s)=\frac{D(z,w)-P(w)}{w^{m-1}},
                \qquad w=\phi(z,s),\quad s\ne0 .
\end{equation}
For fixed $s$ the function $Q$ is holomorphic in $z$ and
\begin{equation}\label{e:qsize}
                     |Q(z,s)|\le C\,\nu(C|w|)/|w|
\end{equation}
on compact discs. If $h_\sigma$ is the change of plaque parameter
under $T_\omega$, where $\sigma=\omega(0)$, then
\begin{equation}\label{e:qshift}
 \begin{aligned}
 h_\sigma'(0)&=e^{-a\sigma}\in\R^*,\\
 Q(z+\omega(w),h_\sigma(s))-Q(z,s)&=\omega'(w)/w^{m-1}.
 \end{aligned}
\end{equation}
\end{lem}
\begin{proof}
For $s\ne0$ the slope is holomorphic and nonvanishing on the
lifted plaque. Thus $Q(\cdot,s)$ is holomorphic, and
\eqref{e:finiteD} gives~\eqref{e:qsize}.

Read the real parameter of $T_\omega(0,\phi(0,s))$ in the target
flow box. By Lemma~\ref{l:regularity} this defines a $C^1$
diffeomorphism germ $h_\sigma$ satisfying
\begin{equation}\label{e:return}
            \phi\big(\omega(\phi(0,s)),h_\sigma(s)\big)=\phi(0,s).
\end{equation}
Since $\phi_z(\sigma,0)=0$, differentiation at zero gives
$u_0e^{a\sigma}h_\sigma'(0)=u_0$. Thus $h_\sigma'(0)=e^{-a\sigma}$
is the reciprocal of the return multiplier along $\sigma$ in
Lemma~\ref{l:line}. By continuation, the translated graph has
parameter $h_\sigma(s)$. As $T_\omega$ fixes $w$,
\eqref{e:reciprocal} gives the second identity in~\eqref{e:qshift}.
\end{proof}

\subsection{An integral over the period parallelogram}

Both period translations preserve $|w|$. Put $r=e^{-v}$ and
$z_0=x+\tau_0 y$ for $0\le x,y\le1$. For large $v$ and each
sign $\epsilon=\pm1$ consider
\begin{equation}\label{e:tube}
 z=x+\tau(w)y,\qquad w=\phi(z,s),\qquad |w|=r,\qquad
                            \operatorname{sign}s=\epsilon .
\end{equation}
\begin{lem}\label{l:tube}
For each sign, \eqref{e:tube} defines a unique $C^1$ parametrization
near the central leaf. Uniformly on the square, $|s|\asymp r$ and
\begin{equation}\label{e:tubeest}
 \begin{aligned}
 z&=z_0+O_{C^1}(r^m),\\
 w/r&=\epsilon\,\frac{u_0 e^{az_0}}{|u_0 e^{az_0}|}
                          +O_{C^1}(\nu(Cr)).
 \end{aligned}
\end{equation}
Here the estimates include first derivatives in $x,y,v$.
\end{lem}
\begin{proof}
First fix $s=\epsilon e^{-u}$. By Lemma~\ref{l:regularity},
with $U(z)=u_0e^{az}$,
\[
 \phi(z,s)/s=U(z)+O(\nu(C|s|)),\qquad
 \phi_s(z,s)=U(z)+O(\nu(C|s|)).
\]
For $m\ge2$ we used local Lipschitz continuity of $\phi_s$.
The error in $\phi/s$ satisfies the same bound after one
$z$-derivative by Cauchy's formula and after one $u$-derivative
since $\partial_u(\phi/s)=\phi/s-\phi_s$.

Solve $z=x+\tau(\phi(z,s))y$ near $z_0$. The derivative in $z$
of the right side is $O(|s|^m)$ and its value at $z_0$ differs
from $z_0$ by $O(|s|^m)$. Contraction on a fixed small disc and
implicit differentiation give $z=z_0+O_{C^1}(|s|^m)$ in $x,y,u$.
It follows that
\[
       v=-\log|w|=u-\log|U(z_0)|+O_{C^1}(\nu(C|s|)).
\]
In particular $v_u$ tends uniformly to one. We can solve for $u$
with bounded first derivatives and $e^{-u}\asymp r$.
Substituting into $w/|w|=\epsilon(\phi/s)/|\phi/s|$
proves~\eqref{e:tubeest}.
\end{proof}

Let $S_v^\epsilon$ denote the square in~\eqref{e:tube} with
orientation $dx\wedge dy$. On either sheet define
\begin{equation}\label{e:flux}
 \Omega=Q(z,s)\,dz\wedge\frac{dw}{w},\qquad
 \mathcal I(v)=\frac12\sum_{\epsilon=\pm1}
                                     \int_{S_v^\epsilon}\Omega .
\end{equation}
Averaging allows a period to interchange the two sides of $M$.

\begin{lem}\label{l:opposite}
For $V>U$ with $U$ sufficiently large,
\[
 \mathcal I(V)-\mathcal I(U)=\frac12\sum_{\epsilon=\pm1}
   \int_0^1\int_U^V\frac{\tau'(w)}{w^m}\,\partial_v w\,dv\,dx,
       \qquad w=w(x,0,v,\epsilon).
\]
\end{lem}
\begin{proof}
Since $Q$ has the period increments in~\eqref{e:qshift}, we work
separately on the two lifted boxes $B^\epsilon$ over $U\le v\le V$.
Each stays away from $s=0$ for finite $V$. On each sheet the
inverse of the parametrization in Lemma~\ref{l:tube} is given by
\[
  v=-\log|w|,\qquad y=\frac{\operatorname{Im}z}{\operatorname{Im}\tau(w)},
  \qquad x=\operatorname{Re}z-y\operatorname{Re}\tau(w).
\]
In flow box coordinates,
\[
        \Omega=Q(z,s)\frac{\phi_s(z,s)}{\phi(z,s)}\,dz\wedge ds .
\]
The coefficient is continuous and holomorphic in $z$. Convolution
in $s$ on a slightly larger box avoiding $s=0$ gives smooth closed
forms converging uniformly up to every face. Applying Stokes'
theorem to these forms on each $C^1$ box and passing to the limit
gives $\int_{\partial B^\epsilon}\Omega=0$ even when $m=1$.

Orient the boxes by $dx\wedge dy\wedge dv$. The maps $T_1,T_\tau$
pair opposite faces. Since $d(z+\omega(w))\wedge dw=dz\wedge dw$,
only the increment of $Q$ in~\eqref{e:qshift} contributes.
The $x$-faces cancel because the first period is constant.

At $y=0,1$ the orientations are $dx\wedge dv$ and $-dx\wedge dv$,
respectively. Pulling the two contributions back to $y=0$, where
$z=x$, gives
\[
  -\frac{\tau'(w)}{w^{m-1}}\,dx\wedge\frac{dw}{w}
      =-\frac{\tau'(w)}{w^m}\,\partial_v w\,dx\wedge dv .
\]
Stokes' formula equates $\mathcal I(V)-\mathcal I(U)$ to
the negative of the averaged side integral.
\end{proof}

\begin{prop}\label{p:flux}
For some constant $C_*$,
\begin{equation}\label{e:flux-asymptotic}
                \mathcal I(v)=-mc\,v+C_*+O(\nu(Ce^{-v})).
\end{equation}
\end{prop}
\begin{proof}
By~\eqref{e:period-series},
$\tau'(w)/w^m=mc/w+H_0'(w)$ with $H_0$ holomorphic near zero
and $H_0(0)=0$. On $y=0$, \eqref{e:tubeest} gives a continuous
choice of logarithm for large $v$ with
\[
 \log w=-v+\sqrt{-1}\,\arg(\epsilon u_0)
          +\sqrt{-1}\,x\operatorname{Im} a+O(\nu(Ce^{-v})).
\]
Put
\[
 \mathcal B(v)=\frac12\sum_{\epsilon=\pm1}\int_0^1
            (mc\log w+H_0(w))(x,0,v,\epsilon)\,dx .
\]
Integrating in $v$ in Lemma~\ref{l:opposite} gives
\begin{equation}\label{e:exact-flux}
                 \mathcal I(V)-\mathcal B(V)
                    =\mathcal I(U)-\mathcal B(U).
\end{equation}
Since $H_0(w)=O(e^{-v})$, the expansion of $\log w$ in
$\mathcal B(v)$ gives~\eqref{e:flux-asymptotic} via~\eqref{e:exact-flux}.
\end{proof}

\begin{cor}\label{c:all-scales}
The lower bound~\eqref{e:little} holds for every $C^m$ foliated
germ with varying transverse line.
\end{cor}
\begin{proof}
By~\eqref{e:tubeest} the coefficient of $dx\wedge dy$ in
$dz\wedge dw/w$ on either square is
\begin{equation}\label{e:lambda}
 \lambda+O(\nu(Cr)),\qquad
  \lambda=\sqrt{-1}\,\big(\operatorname{Im}(a\tau_0)
               -\tau_0\operatorname{Im}a\big)
         =\sqrt{-1}\,(\operatorname{Im}\tau_0)\bar a .
\end{equation}
For large $v$, the nonzero coefficient $mc$
in~\eqref{e:flux-asymptotic} and the bound~\eqref{e:qsize} give
\[
        \tfrac12|mc|\,v\le|\mathcal I(v)|
             \le C\max_{\epsilon=\pm1}\,\max_{S_v^\epsilon}|Q|
             \le C'\nu(Cr)/r \le C''\nu(r)/r .
\]
The last inequality follows from~\eqref{e:subdivide}.
Subtracting $r$ from $\nu(r)$ gives $\mu_M(r)\ge c_M r\log(1/r)$
for every sufficiently small $r$, after decreasing $c_M>0$.
\end{proof}

\begin{rem}\label{r:mean}
The maximum in~\eqref{e:little} gives no estimate on a prescribed
transversal. If $\mu_M(h)=O(h\log(1/h))$,
the mean on the squares $S_v^\epsilon$ satisfies
\[
 \mathcal Q(v):=\frac12\sum_{\epsilon=\pm1}\int_{[0,1]^2}
       Q(z,s)\,dx\,dy
 =-\frac{mc}{\lambda}\,v+C_M+O\big((1+v)^2e^{-v}\big).
\]
Indeed $Q=O(1+v)$ by~\eqref{e:qsize}. By~\eqref{e:lambda},
$\mathcal I(v)=\lambda\mathcal Q(v)+O((1+v)^2e^{-v})$ with
$\lambda\ne0$, so the formula follows from Proposition~\ref{p:flux}.
For a cooriented germ it holds on each side separately.
\end{rem}

\subsection{A germ with varying transverse line}

Write $\tau_0=x+\sqrt{-1}\,y$ with $y>0$. Set
\[
                a_0=\frac{2\pi}{y},\qquad
                \delta(w)=\frac{a_0}{2\pi\sqrt{-1}}\big(\tau(w)-\tau_0\big)
                        =w^m d(w).
\]

\begin{lem}\label{l:lifted-germ}
Set $w(z,0)=0$. For real $s\ne0$ sufficiently small, the equations
\begin{equation}\label{e:sharp}
         w=s e^L,\qquad
         L+\delta(s e^L)(L+\log|s|)=a_0z,\qquad
         \lim_{s\to0}L=a_0z
\end{equation}
define holomorphic graphs in $z$ on each fixed compact disc.
Their germs are preserved by the deck transformations.
\end{lem}
\begin{proof}
Replace $s^m\log|s|$ by an independent complex variable $t$.
The equation becomes
\begin{equation}\label{e:two-variables}
                  L+e^{mL}d(s e^L)(s^m L+t)=a_0z .
\end{equation}
At $s=t=0$ the derivative in $L$ is one. On each compact disc
in $z$ the holomorphic implicit function theorem gives compatible
solutions $L=\mathcal U(z,s,t)$ for small $|s|,|t|$.
Set $t=s^m\log|s|$ for both signs of $s$.

The transformations~\eqref{e:deck} lift to
\begin{equation}\label{e:lifts}
 \begin{aligned}
  \widetilde T_1(z,s,L)&=(z+1,\ e^{-a_0}s,\ L+a_0),\\
  \widetilde T_\tau(z,s,L)&=(z+\tau(w),\ e^{-a_0x}s,\ L+a_0x+2\pi\sqrt{-1}).
 \end{aligned}
\end{equation}
Both preserve $w$. In~\eqref{e:sharp} the left side of the
equation for $L$ increases by $a_0$ in the first case and by
\[
                a_0x+2\pi\sqrt{-1}+2\pi\sqrt{-1}\,\delta(w)=a_0\tau(w)
\]
in the second. The limits of $L$ transform accordingly, so
uniqueness gives compatibility under both translations.
\end{proof}

\begin{lem}\label{l:germ-modulus}
The graphs of Lemma~\ref{l:lifted-germ} descend to an embedded
$C^m$ Levi-flat germ along $E$ with transverse line $e^{a_0z}\R$.
Its derivatives of order $m$ have modulus $O(h\log(1/h))$.
\end{lem}
\begin{proof}
By~\eqref{e:two-variables}, $e^{\mathcal U}-e^{a_0z}$ belongs to
the ideal $(s^m,t)$. For holomorphic functions $A_0,B_0$ we have
\begin{equation}\label{e:log-terms}
 w-se^{a_0z}=s^{m+1}\big(A_0(z,s,t)+B_0(z,s,t)\log|s|\big),
                       \qquad t=s^m\log|s| .
\end{equation}
On the complex disc of radius $|s|/2$ about a nonzero real $s$
take the branch of $\log s$ or $\log(-s)$ real at its center.
Cauchy's estimates in~\eqref{e:log-terms} give
\begin{equation}\label{e:log-der}
 \left|\partial_s^k(w-se^{a_0z})\right|
       \le C_k|s|^{m+1-k}(1+|\log|s||),\qquad 0\le k\le m+1 .
\end{equation}
The bounds persist under plaque differentiation. Thus the
derivatives through order $m$ extend continuously across zero.
Integrating~\eqref{e:log-der} for $k=m+1$ over an interval
of length $h$ gives modulus $O(h\log(1/h))$ in $s$.
Plaque derivatives give Lipschitz control in the other variables.

Since $w_s(z,0)=e^{a_0z}$, projection onto a suitable fixed real line
gives embedded graph coordinates locally at every point of $E$.
The inverse function theorem and chain rule preserve the modulus.

Cover a fundamental parallelogram by finitely many such charts.
After shrinking, \eqref{e:lifts} identifies their germs on overlaps,
giving the embedded hypersurface with line $e^{a_0z}\R$.
\end{proof}

\begin{lem}\label{l:sharp}
There exists a transverse slice $z=z_0$ of the germ in
Lemma~\ref{l:germ-modulus} on which the $m$th derivative of a
defining graph has modulus at least $c_0h\log(1/h)$ for all
sufficiently small $h>0$, with $c_0>0$.
\end{lem}
\begin{proof}
Since $d(0)\ne0$, choose $z_0$ with
$\gamma=\operatorname{Im}(d(0)e^{ma_0z_0})\ne0$.
Equation~\eqref{e:sharp} gives
\[
 e^{-a_0z_0}w=s-d(0)e^{ma_0z_0}s^{m+1}\log|s|+O(|s|^{m+1}).
\]
Write $e^{-a_0z_0}w=v+\sqrt{-1}\,\rho(v)$ with $v$ real. Then
\begin{equation}\label{e:lower-log}
             \rho(v)=-\gamma v^{m+1}\log|v|+O(|v|^{m+1}).
\end{equation}
The Taylor polynomial of $\rho$ through degree $m$ vanishes.
If $\mu$ is the modulus of $\rho^{(m)}$, Taylor's formula gives
$|\rho(v)|\le |v|^m\mu(|v|)/m!$. Hence~\eqref{e:lower-log} implies
$\mu(h)\ge c_0 h\log(1/h)$ for all small $h>0$ with $c_0>0$.
\end{proof}

\par\Needspace{5\baselineskip}
\begin{proof}[Proof of Theorem~\ref{t:period}]
Corollary~\ref{c:all-scales} proves~\eqref{e:little} for every
germ with varying line. In the given family,
Lemma~\ref{l:germ-modulus} supplies an embedded germ attaining
the matching upper bound. Lemma~\ref{l:sharp} locates a transverse
slice on which this order is attained.
\end{proof}

The constructed germ is $C^{m,\alpha}$ for every $0<\alpha<1$.
For a $C^r$ germ with varying line, a modulus
$o(h\log(1/h))$ at order $r$ forces $m(E)>r$.
If $m(E)<r$, derivatives of order $m(E)$ are Lipschitz, and
if $m(E)=r$, the assumed modulus contradicts~\eqref{e:little}
directly.

\Needspace{12\baselineskip}
\begin{prop}\label{p:multiple-sharp}
Let $E_b$ be a smooth fiber support of multiplicity $d=d_b$ with
$m_b<\infty$, and put $k=dm_b$. If a $C^k$ foliated germ $M$
along $E_b$ has varying line on the cover, its modulus at order
$k$ satisfies $\mu_M(h)\ge c_M h\log(1/h)$ for all sufficiently
small $h>0$. An embedded cooriented germ with varying line attains
the matching upper bound.
\end{prop}
\begin{proof}
On the cover of Lemma~\ref{l:cyclic} the period has order $k$.
Since the covering is locally biholomorphic, the graph charts
lift with unchanged modulus. Theorem~\ref{t:period} gives the
lower bound.

Choose the marking of Lemma~\ref{l:decknormal} and apply
\eqref{e:sharp} with $m=k$. Since $\delta(\zeta w)=\delta(w)$,
the generator $G$ in~\eqref{e:cyclic} lifts to
\[
 (z,s,L)\longmapsto\left(z+\frac{\tau(w)}d,\,
            e^{-a_0 x/d}s,\,L+\frac{a_0 x+2\pi\sqrt{-1}}d\right).
\]
It sends $s e^L$ to $\zeta w$ and adds $2\pi\sqrt{-1}/d$ to
$L+\log|s|$. Thus it increases the left side of the equation for
$L$ by
\[
       \frac{a_0 x+2\pi\sqrt{-1}+2\pi\sqrt{-1}\,\delta(w)}d
                     =\frac{a_0\tau(w)}d .
\]
The limit $L\to a_0z$ transforms accordingly. Uniqueness
in~\eqref{e:two-variables} gives invariance under $G$. The free action and
positive parameter multipliers give an embedded cooriented germ
downstairs with modulus $O(h\log(1/h))$ at order $k$.
\end{proof}

\subsection{Ramification of the marked period}

For the nonconstant $j$-invariant of $p$, let $D_j$ be its degree
and $e_b$ its local degree at $b$. In the notation
of~\eqref{e:maxperiod}, put
\[
 \kappa_b=\begin{cases}
  3& j(b)=0,\\
  2& j(b)=1728,\\
  \infty& j(b)=\infty,\\
  1&\text{otherwise},
 \end{cases}
 \qquad e_b/\infty=0 .
\]
At a smooth support the invariant $j$ is finite and
\begin{equation}\label{e:moduli}
                    m_b=e_b/\kappa_b .
\end{equation}
Indeed the period on the cover is $\widehat\tau_b(w^{d_b})$.
The modular function has local degree $\kappa_b$ at
$\widehat\tau_b(0)$, the order of the stabilizer in
$\operatorname{PSL}_2(\Z)$. Its composition with $\widehat\tau_b(t)$
is $j(t)$, so $e_b=\kappa_bm_b$. In particular $m_b$ is intrinsic.

\begin{lem}\label{l:poles}
The degree of $j$ and the number of singular supports satisfy
$D_j\le12$ and $\#\Sigma_p\le6+D_j/2$.
\end{lem}
\begin{proof}
The Euler numbers of the fibers sum to $e(Z)=12$ by
Section~\ref{sec:elliptic}. By Kodaira's classification
\cite[Chapter~V]{BHPV}, a pole of order $n$ contributes at least
$n$ (type $I_n$, possibly multiple, or $I_n^*$).
A singular support over a finite value of $j$ contributes at
least two. If $s_\infty$ counts the distinct poles, then
\[
      12\ge D_j+2(\#\Sigma_p-s_\infty),\qquad s_\infty\le D_j .
\]
Both bounds follow.
\end{proof}

\begin{prop}\label{p:ramification}
For $p$ with or without multiple fibers,
\begin{equation}\label{e:ramification}
 \begin{aligned}
 R_p:=\sum_{b\notin\Sigma_p}(m_b-1)
      &=-2+\#\Sigma_p-\frac{D_j}{6}-\sum_{b\in\Sigma_p}\frac{e_b}{\kappa_b},\\
 0\le R_p&\le 4+D_j/3\le8 .
 \end{aligned}
\end{equation}
In particular $m_p\le d_*(R_p+1)\le9d_*$.
\end{prop}
\begin{proof}
Riemann--Hurwitz gives $\sum_b(e_b-1)=2D_j-2$. Replacing $e_b$
by $e_b/\kappa_b$ subtracts $2D_j/3$, $D_j/2$ and $D_j$ over
$0$, $1728$ and $\infty$, respectively. Removing the terms over
$\Sigma_p$ and applying~\eqref{e:moduli} gives the identity.

Each $m_b-1$ is nonnegative. Dropping the last sum and applying
Lemma~\ref{l:poles} gives $R_p\le -2+6+D_j/2-D_j/6\le8$.
Thus $d_bm_b\le d_*(R_p+1)$ at every smooth support.
\end{proof}

\subsection{The Weierstrass differential}

Assume $p$ has no multiple fibers. Its Weierstrass equation
determines the individual period orders.

\begin{lem}\label{l:weier}
The fibration $p$ has a section. In its minimal Weierstrass model
\begin{equation}\label{e:weierstrass}
           y^2=x^3+Ax+B,\qquad A\in H^0(\PP^1,\OO(4)),\quad
                                 B\in H^0(\PP^1,\OO(6)),
\end{equation}
the differential
\begin{equation}\label{e:W}
 \mathcal W=2A\,dB-3B\,dA\in
       H^0(\PP^1,\Omega^1_{\PP^1}\otimes\OO(10))
                       \simeq H^0(\PP^1,\OO(8))
\end{equation}
is nonzero.
\end{lem}
\begin{proof}
Since $p$ is relatively minimal with $\chi(\OO_Z)=1$ and no
multiple fibers, the canonical bundle formula
\cite[Chapter~V, \S12]{BHPV} gives $-K_Z\sim F_p$.
As $K_Z^2=0$, the rational surface $Z$ is not minimal.
A $(-1)$-curve meets $F_p$ once by adjunction and is a section.
Now~\eqref{e:weierstrass} follows from Sch\"utt and
Shioda~\cite[\S8.4]{SS}.

Changing $(A,B)$ to $(u^4A,u^6B)$ multiplies $\mathcal W$ by $u^{10}$,
since the terms in $du$ cancel. Thus~\eqref{e:W} is global. Put
$\Delta_0=4A^3+27B^2$. Since
\[
           d(B^2/A^3)=B\mathcal W/A^4,\qquad
                          j=1728\cdot4A^3/\Delta_0 ,
\]
nonconstancy of $j$ implies $\mathcal W\ne0$.
\end{proof}

\begin{lem}\label{l:exact-period}
At every smooth fiber $E=p^{-1}(b)$, the differential $\mathcal W$ satisfies
\begin{equation}\label{e:orderW}
                          \ord_b \mathcal W=m(E)-1 .
\end{equation}
\end{lem}
\begin{proof}
Since $\Delta_0(b)\ne0$, at least one of $A,B$ is a unit at $b$.
Differentiating the formula for $j$ gives
\[
       dj=-1728\cdot108\,\frac{A^2B}{\Delta_0^2}\mathcal W .
\]
If $A(b)B(b)\ne0$, then $\kappa_b=1$, so
$\ord_b\mathcal W=\ord_b dj=e_b-1=m(E)-1$ by~\eqref{e:moduli}.

If $\ord_b A=k>0$, then $\ord_b j=3k$ and $\kappa_b=3$.
If $\ord_b B=k>0$, then $j-1728=-1728\cdot27B^2/\Delta_0$
has order $2k$ and $\kappa_b=2$. In both cases~\eqref{e:moduli}
gives $m(E)=k$. In~\eqref{e:W} one term has order $k-1$ and
the other has order at least $k$, proving~\eqref{e:orderW}.
\end{proof}

\begin{lem}\label{l:budget}
The smooth fibers of $p$ satisfy
\begin{equation}\label{e:budget}
       \sum_{E\ {\rm smooth}}(m(E)-1)
             =8-\sum_{\Delta_0(b)=0}\ord_b \mathcal W\le8 .
\end{equation}
In particular $m_p\le9$. For general Weierstrass coefficients there
are eight smooth fibers with $m(E)=2$ and all other smooth fibers
have $m(E)=1$.
\end{lem}
\begin{proof}
Subtracting the orders of $\mathcal W$ at the singular fibers
from $\deg\OO(8)=8$ gives~\eqref{e:budget} by
Lemma~\ref{l:exact-period}, hence $m_p\le9$.

At a fixed point of the base a common zero of $A,B$ imposes
two conditions. Away from common zeros, a multiple zero of
$\Delta_0$ imposes one condition on the values and one on
the first derivatives.

In a local frame the coefficients of $\mathcal W$ and its derivative are
\[
             2AB'-3BA',\qquad 2AB''-3BA''-A'B' .
\]
Away from $A=B=0$, these impose independent conditions on the
first and second derivatives. The jets are unrestricted. Each
bad locus has codimension at least two at a fixed point, and the
point varies in a curve. Thus general $A,B$ have no common zero
and both $\Delta_0$ and $\mathcal W$ have only simple zeros.

At a zero of $\Delta_0$ with $AB\ne0$,
$A\,d\Delta_0=27B\mathcal W$. Thus a common zero of $\Delta_0$
and $\mathcal W$ would be a multiple discriminant zero. For general $A,B$ the
eight simple zeros of $\mathcal W$ lie over smooth fibers.
By~\eqref{e:orderW} these have $m(E)=2$ and every other
smooth fiber has $m(E)=1$.
\end{proof}

\subsection{The global classification}

We again allow multiple fibers.

\begin{proof}[Proof of Theorem~\ref{t:ellbound}]
Let $M$ be a connected closed $C^{r,1}$ Levi-flat hypersurface
with $r\ge m_p$. At any compact vertical leaf $E_b$, put
$k=d_bm_b\le m_p$. The $k$th derivatives of the local graphs are
Lipschitz, so their modulus is $O(h)$. Proposition~\ref{p:multiple-sharp}
therefore forces a constant transverse line on the cover.

By Proposition~\ref{p:holonomy}, $M$ is the inverse image of a
circle of regular values under $p$ or a rational curve fibration.
The circle is $C^{r,1}$ by Lemma~\ref{l:circle}.

Proposition~\ref{p:ramification} gives $m_p\le9d_*$, hence
$m_p\le9$ without multiple fibers. For general Weierstrass
coefficients Lemma~\ref{l:budget} gives $m_p=2$.
\end{proof}

\begin{cor}\label{c:exceptions}
Let $M$ be a connected closed $C^{r,1}$ Levi-flat hypersurface,
$r\ge1$, which is not the inverse image of a circle of regular
values under $p$ or any rational curve fibration. Then $p(M)=\PP^1$
and its compact leaves are the $E_b$ with $b\in B_M$. They satisfy
\begin{equation}\label{e:weighted}
 \begin{aligned}
 d_bm_b&>r\quad(b\in B_M),\qquad
       \sum_{b\in B_M}\left\lfloor r/d_b\right\rfloor\le R_p,\\
 1\le \#B_M&\le \lfloor R_p/r\rfloor+\#\{b\notin\Sigma_p:d_b>1\}.
 \end{aligned}
\end{equation}
There is at most one multiple fiber. In particular $\#B_M\le
\lfloor R_p/r\rfloor+1$. Without multiple fibers there are at most
$\lfloor 8/r\rfloor$ compact leaves.
\end{cor}
\begin{proof}
By Proposition~\ref{p:holonomy}, $p(M)=\PP^1$ and the compact
leaves are exactly the $E_b$ for $b\in B_M\ne\varnothing$.
As in the proof of Theorem~\ref{t:ellbound},
Proposition~\ref{p:multiple-sharp} forces $d_bm_b>r$. Hence
\[
  \sum_{b\in B_M}\left\lfloor r/d_b\right\rfloor
        \le\sum_{b\in B_M}(m_b-1)\le R_p .
\]
Each $b$ with $d_b=1$ contributes $r$, so there are at most
$\lfloor R_p/r\rfloor$ such values.

If $n_i$ are the multiplicities of all multiple fibers, the canonical bundle
formula~\cite[Chapter~V, \S12]{BHPV} gives
\[
     K_Z\equiv\left(-1+\sum_i(1-1/n_i)\right)F_p .
\]
By~\eqref{e:ell} the coefficient is negative. Each summand is at
least $1/2$, so at most one multiple fiber occurs. This proves
\eqref{e:weighted}. Without multiple fibers $R_p\le8$ gives
$\#B_M\le\lfloor8/r\rfloor$.
\end{proof}

Lemma~\ref{l:circle} preserves smooth and real analytic regularity.
Both types of fibrations occur on the blowup of the nine base
points of a general cubic pencil. The cubic pencil gives $p$,
and the lines through one base point give a rational curve fibration.

\begin{ex}[The Hesse pencil]\label{x:hesse}
Blow up the nine base points of $x^3+y^3+z^3-3txyz=0$.
At a finite singular point, $x^2=tyz$, $y^2=tzx$, $z^2=txy$
force $xyz\ne0$ and $t^3=1$. At these three parameters and at
infinity the cubic is a triangle of lines. Each line contains
three base points and the vertices are not base points, so the
four singular fibers have type $I_3$.

The exceptional curves are sections, so there are no multiple
fibers. Each of the four poles of $j$ has order three. Hence
$D_j=12$ and~\eqref{e:ramification} gives $R_p=-2+4-2=0$.
Every smooth fiber has period order one. The classification of
Theorem~\ref{t:ellbound} holds already for $C^{1,1}$ hypersurfaces.
\end{ex}
\Needspace{12\baselineskip}
\begin{ex}\label{x:models}
The period orders $m_p=9$ and $m_p=2$ both occur.
In an affine coordinate $t$ take
\begin{equation}\label{e:models}
\begin{array}{c|c|c|c}
 &A&B&\mathcal W/dt\\ \hline
 {\rm I}&1+t^3&8+12t^3+3t^6&9t^8\\
 {\rm II}&1+t^4&1+t+t^5&-2(t^8+6t^3-1).
\end{array}
\end{equation}
Homogenize to the degrees in~\eqref{e:weierstrass}. In both models
$\Delta_0$ and $\mathcal W$ have degrees twelve and eight in this chart,
so neither vanishes at infinity. The coefficients have no common
zero.

In model I, $\Delta_0(0)\ne0$. In model II put $P=t^8+6t^3-1$.
Modulo five, $P'=3t^2(t+1)^5$ and $P(0)P(-1)\ne0$, so $P$ is
square-free. Modulo two, $P=(t+1)^8$ and $\Delta_0(1)=1$.
Since $P$ is monic, a nonconstant common factor over $\mathbb Q$
would give one modulo two. Thus $P$ and $\Delta_0$ are coprime.

A multiple zero of $\Delta_0$ would be a zero of $\mathcal W$. Hence both
models give rational elliptic surfaces with twelve nodal fibers
\cite[\S\S4.3 and~8.4]{SS}.

By~\eqref{e:orderW}, model I has $m(E)=9$ at zero and model II
has $m(E)=2$ at the eight roots of $P$. Every other smooth fiber
in each model has $m(E)=1$. Thus the upper bound $m_p\le9$ in
the absence of multiple fibers is attained. Theorem~\ref{t:period}
and Proposition~\ref{p:multiple-sharp} give sharp estimates for
germs along a compact leaf. Whether the global classification in
Theorem~\ref{t:ellbound} holds for model I at lower regularity
is a separate question.
\end{ex}

\par\Needspace{5\baselineskip}\medskip
\noindent\textbf{Declaration of AI use.}
Generative AI, including OpenAI Codex, assisted in developing and
checking parts of the proofs, performing algebraic calculations,
revising the text and checking references. The authors are
responsible for the manuscript.

\par\Needspace{12\baselineskip}

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textsc{Kefeng Liu}\\
Mathematical Sciences Research Center, Chongqing University of Technology,\\
Chongqing 400054, China\\
\href{mailto:kefengliu@cqut.edu.cn}{\texttt{kefengliu@cqut.edu.cn}}
\par\bigskip
\textsc{Liangdi Zhang}\\
Mathematical Sciences Research Center, Chongqing University of Technology,\\
Chongqing 400054, China\\
\href{mailto:ldzhang91@163.com}{\texttt{ldzhang91@163.com}}
\end{minipage}
\end{document}